%% file: main.tex
\PassOptionsToPackage{expansion=false}{microtype}

\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[paper=a4paper,textwidth=156mm,textheight=242mm,centering,
            headsep=15pt,footskip=24pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,enumitem,microtype,xcolor,tikz}
\definecolor{ink}{HTML}{173D56}
\definecolor{sea}{HTML}{00665C}
\definecolor{rust}{HTML}{984326}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=sea,urlcolor=ink,
            bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Counting circuit packings by size},
            pdfsubject={Matroid corank, exact counting and graph algorithms},
            pdfauthor={Lucas Wolff},pdflang={en}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt,topsep=4pt,parsep=0pt}
\setlist[itemize]{leftmargin=*,itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\step}[1]{\par\smallskip\noindent\keepheading\textit{#1.}\enspace}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\sm}{\smallsetminus}
\newcommand{\od}{\mathbin{\dot\cup}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\gb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_q}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ind}[1]{\mathbf 1\{#1\}}
\newcommand{\Pclass}{\mathrm{\#P}}
\newcommand{\SH}{\mathrm{SH}}
\newcommand{\cSH}{\mathrm{\#SH}}
\newcommand{\rowH}{H_{\square}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newmarks\sectiontitles
\newcommand{\headertext}[1]{\marks\sectiontitles{#1}}
\newcommand{\keepheading}{\headertext{\thesection.\enspace\thisheading}}
\newcommand{\heading}[1]{\section{#1}\def\thisheading{#1}\keepheading}
\newcommand{\subhead}[1]{\subsection{#1}\keepheading}
\makeatletter
\def\ps@paper{%
  \def\@evenhead{\normalfont\small\thepage\hfil\scshape
    Counting circuit packings by size\hfil\hphantom{\thepage}}%
  \def\@oddhead{\normalfont\small\hphantom{\thepage}\hfil\scshape
    \firstmarks\sectiontitles\hfil\normalfont\thepage}%
  \let\@evenfoot\@empty\let\@oddfoot\@empty}
\makeatother
\title{Counting circuit packings by size}
\author{Lucas Wolff}
\date{}
\begin{document}
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\pagestyle{paper}
\raggedbottom
\begin{abstract}
A circuit packing is an unordered family of pairwise disjoint circuits
in a matroid. The deficit $d$ is the corank minus the maximum packing size.
Deleting forced fundamental circuits preserves the number of maximum
packings. For disjoint fundamental circuits of one basis, optional
reinsertion recovers every count if their union has connectivity zero
and undercounts individual circuits otherwise.
Over each fixed finite field $\mathbb{F}_q$, a one-query metric reduction
shows that counting individual circuits is $\mathrm{\#P}$-hard even given
the unique maximum packing, $d$ and a prescribed deletion leaving the
packing polynomial $(1+t)^{2d}$. For any $n$-column matrix over this field
we compute all original packing counts in polynomial space and time
$O^*(q^{d^2/4+O_q(d)})$ or $O^*((n+1)^{O_q(d)})$.
For cycles the exponent is $O(d)$, and for bonds it is
$O(d\log(d+2))$, dropping to $O(d)$ for one bond.
Under the counting Satisfiability Hypothesis, hence also under its
decision version, we determine exponent powers for different length caps.
Under the separate $k\times k$ Clique Hypothesis we match exponent orders
for matrices with no length cap or with a suitable cap $n\le C_q d^8$,
and for one and two bonds.
\end{abstract}
\maketitle
\input{introduction}

\section*{Methodology}
\headertext{Methodology}\nobreak
The author initiated a computational complexity project in September 2026
with GPT-6~Astra. The research continued with GPT-6.2~Astra in November
and GPT-6.3~Astra in December. The author contributed to the initial ideas
and subsequent changes of direction, coordinated independent AI reviews
and worked on the readability and coherence of the paper.

GPT-6.3~Astra and Gemini~4~Neon contributed extensively to drafting and
revision, mathematical review and literature checks. The
\href{https://github.com/LucBefpon/counting-circuit-packings/tree/v1.0.0}{GitHub supplement}
compares counting formulas with direct enumeration and checks the
prescribed deletion order on small instances. No proof relies on these tests.

\input{structure}
\input{field}
\input{cycles}
\input{bonds}
\input{encoding}
\input{tours}
\input{shores}
\input{powers}
\input{rows}
\appendix
\input{short}
\input{external}
\clearpage

\input{references}
\end{document}

%% file: introduction.tex
\heading{Introduction}\label{sec:intro}

Double each edge of a path of length $p\ge2$ and join its ends
(dashed edge, $p=5$ below).
The $p$ doubled links form the unique maximum packing of edge-disjoint
cycles. Every other cycle uses the closing edge and one edge of each
link, so it must stand alone.

\begin{center}
\begin{tikzpicture}[x=1.38cm,y=1cm,line width=.85pt,draw=ink]
 \foreach \i in {0,1,2,3,4} {
   \draw[sea] (\i,0) to[bend left=36] (\i+1,0);
   \draw[sea] (\i,0) to[bend right=36] (\i+1,0);
 }
 \draw[rust,dashed] (0,0) .. controls (.35,1.23) and (4.65,1.23) .. (5,0);
 \foreach \i in {0,...,5} \fill[ink] (\i,0) circle (1.8pt);
 \node[anchor=west,text=ink] at (5.45,.26) {$F(t)=(1+t)^p+2^p t$};
\end{tikzpicture}
\end{center}

Delete one doubled link and then allow it back as an optional
member. This recovers the unique maximum but misses all $2^p$
cycles through the closing edge.

In a finite matroid $N$ on $E$ a circuit is a minimal dependent set,
and $r_N(X)$ is the largest size of an independent subset of $X$.
For a matrix these notions refer to linear dependence of its labelled
columns. A \emph{packing} is an unordered family of pairwise disjoint
circuits, with unused elements allowed. Put
\[
 F_N(t)=\sum_{j\ge0} f_j(N)t^j,\quad
 f_j(N)=\#\{\text{packings of size }j\},\quad
 \pi(N)=\deg F_N,\quad d=R-\pi(N),
\]
where $R=|E|-r_N(E)$ is the corank. Every circuit meets the complement of any
basis, so the \emph{deficit} $d$ is nonnegative. In the example
$R=p+1$ and $d=1$. We seek the original coefficients, including
$f_0=1$ and the count $f_1$ of individual circuits of all lengths.

\subsection*{Results}
For disjoint fundamental circuits of a common basis, reinsertion recovers
$f_1$ exactly when the deleted set has connectivity zero, and then recovers
every coefficient (Theorem~\ref{thm:boundary}). We show how to count
the missing interactions and how to encode hard counts in them.

\begin{theorem}[Algorithms]\label{thm:algorithms}
Given an $n$-column matrix for $N$ over a fixed finite field $\F_q$,
one can compute $F_N$ in polynomial space in either time
\[
 O^*\big(q^{d^2/4+O_q(d)}\big)
 \qquad\text{or}\qquad O^*\big((n+1)^{O_q(d)}\big).
\]
For cycles $F$ takes $O^*(3^{6d})$ time in polynomial space,
or $O^*(2^{6d})$ time with exponential space. For bonds $F$ takes
$O^*(2^{O(d\log(d+2))})$ time and $f_1$ takes $O^*((9/2)^{2d})$ time,
both in polynomial space. No algorithm requires a packing or $d$ as input.
\end{theorem}

The key to the field bounds is to keep every label but confine the
interactions between the disjoint groups to a space of dimension at
most $d$. Counting subspaces gives the quadratic exponent. Tracking
which differences of input columns generate those subspaces gives
the length-sensitive alternative.

\begin{theorem}[Exact counting]\label{thm:hardness}
The following scalar functions are $\Pclass$-complete under polynomial-time
metric reductions.
\begin{enumerate}
\item $f_1$ over each fixed finite field,
\item $f_1$ for cycles,
\item $f_1$ and $f_2$ for bonds.
\end{enumerate}
Hardness persists on instances supplied with their unique maximum packing
and true deficit. The graphs can be simple and connected. In \textup{(i)}
the dual can be simple, and we can exhibit fundamental circuits in
every maximum whose deletion leaves the polynomial $(1+t)^{2d}$.
Computing the respective vectors is hard by projection.
\end{theorem}

The class $\Pclass$ counts accepting guesses of polynomial-time verifiers.
A metric reduction decodes one answer in polynomial time using the
source input. The raw answer may be positive on a negative instance.
Our reductions supply valid annotations. Ignoring them gives a total
$\Pclass$ extension.

Unannotated $f_1$ is already $\Pclass$-complete in all three settings
under polynomial-time Turing reductions. For distinct $s,t$, Valiant's
simple $s$--$t$ path count~\cite[problem~14]{Valiant} is the increase
in the cycle count on adding a new vertex adjacent only to $s,t$.
Signed incidence matrices represent cycles over every field. For bonds see
\cite[Proposition~7 and Theorem~3]{GGL}. Theorem~\ref{thm:hardness}
uses one query with the annotations and also covers two bonds.

\step{Conditional comparisons}
The two field algorithms give an exponent of order at most
$\min\{d^2,d\log(n+1)\}$ for fixed $q$. Under either counting or decision
SH the infimum power of $d$ in the exponent is two without a length bound,
one under every cap $n\le C d^K$ with $C>0,\ K>1$, and
$1+\min\{\theta,1\}$ under
$n\le 2^{C d^\theta}$ for fixed $C,\theta>0$. Both the scalar and the
vector have these powers. The graph tasks have power one
(Theorem~\ref{thm:powers}). A power comparison cannot distinguish $d$
from $d\log(d+2)$.

Theorem~\ref{thm:rows} uses Szeider's proposed row-clique hypothesis
for four order lower bounds. Under this hypothesis the exponent $O(d)$
for one bond is optimal up to constant factors, and \emph{two} bonds
already exclude time $O^*(2^{o(d\log(d+2))})$.
We make no linear-order lower claim for cycles.
For each fixed $j\ge1$, Appendix~\ref{app:external} counts packings of
$j$ cycles in polynomial space. Direct enumeration takes
$O_j^*(2^{O_j(d)})$ time unconditionally. Only the faster bound assumes
the stated Ring CSP algorithm.

\subsection*{Conventions and context}
Labels are explicit and distinguish equal columns and parallel edges.
Graphs are finite undirected multigraphs unless restricted. A cycle is
a connected 2-regular edge set on its incident vertices, including a loop
or a pair of parallel edges (a \emph{digon}). A bond is an inclusion-minimal
nonempty cut. Cycles may share vertices. In a graph with $c$ components,
use its cycle matroid for cycles and the dual for bonds. Thus
\[
 R_{\rm cyc}=\beta(G)=|E|-|V|+c,\qquad R_{\rm bond}=|V|-c .
\]
Indeed the incidence matrix over $\F_2$ (zero for loops) has rank
$|V|-c$ by a spanning forest. Its kernel consists of edge sets of even
degree at every vertex and its row space of cuts. The minimal nonempty even sets are cycles, by following edges
until a vertex repeats. Direct sums multiply $F$ and add deficits,
since their circuits are precisely those of the summands.

All bounds concern uniform deterministic bit algorithms with binary
outputs. Logarithms are binary unless a base is shown.
We use $O^*$ to suppress a fixed polynomial
in the full explicit input bit length, including any supplied data.
The \emph{length} $n$ of a represented matroid always counts labels.
The field is fixed separately for each result. Even the sum of all
coefficients is at most $(n+1)^n$, by numbering members by their least
labels and recording the member of each label, or zero. Counts are
ordinary integers, also in positive characteristic.

\step{Earlier work}
The corank bound is dual to \cite[(1.8)]{Oxley78}. Seymour~\cite{Seymour}
covers a coloopless matroid by at most $d$ circuits plus one per
component. For the cycle deficit see \cite{HRRR,Regen}. Zhou~\cite{Zhou}
uses conflicts between fundamental circuits to study packing below the
corank. The companion~\cite[Theorems~1--2, \S4.5]{Companion} finds
and counts maxima. Its transform counts all sizes on the residual
input. We reprove the tools needed here.

For ranked inclusion--exclusion and set packings see
\cite{BHKK,BHK,Nederlof}. Hlin\v en\'y~\cite{Hlineny} uses boundary
subspaces for the Tutte polynomial. Bj\"orklund and Kaski
\cite[Theorems 2--3]{BK} study its complexity in the matrix dimension
with polynomially many columns. In general it does not determine
$f_1$~\cite[pp.~133--134]{BO}.

%% file: structure.tex
\heading{What deletion preserves}\label{sec:structure}

Let $A$ be a basis of a finite matroid $N$. For $i\notin A$ the
\emph{fundamental circuit} $G_i$ is the unique circuit in
$A\cup\{i\}$. Indeed this set has nullity one, whereas two distinct
circuits have union of nullity at least two by rank submodularity,
since their intersection is independent. Write
\[
             \kappa_N(X)=r_N(X)+r_N(E\sm X)-r_N(E)
\]
for the connectivity across a split. The following is an application
of the classical separator criterion~\cite[Proposition~4.2.1]{Oxley}.

\begin{theorem}[Deletion boundary]\label{thm:boundary}
Let $G_i$, $i\in O$, be pairwise disjoint fundamental circuits for
the same basis, and $X=\bigcup_{i\in O}G_i$. Then
\[
       (1+t)^{|O|}F_{N\sm X}(t)\ \le_{\rm coeff}\ F_N(t).
\]
Equality holds exactly when $\kappa_N(X)=0$. Otherwise the inequality
is strict at $t^1$. If every maximum packing contains these circuits,
both sides have the same degree and leading coefficient.
\end{theorem}
\begin{proof}
Deletion retains exactly the circuits avoiding $X$. Adjoining any
subset of the deleted groups is injective on these choices. If the
groups are forced, removing and appending all of them are inverse
on maxima.

When the ranks of parts of a partition sum to the total rank, the
union of arbitrary bases of the parts is a basis, since it spans
and has the right size. Thus no circuit crosses parts, as its pieces
would extend to such bases. Inside $X$ we have
\[
        |X|-|O|=|X\cap A|\le r_N(X)
           \le \sum_{i\in O}r_N(G_i)=|X|-|O|.
\]
Hence the only circuits inside $X$ are the groups themselves.
If $\kappa_N(X)=0$ the same argument separates $X$ from its
complement, giving equality. If $\kappa_N(X)>0$ the union of bases
of the two restrictions is dependent. It contains a circuit meeting
both sides, whose one-member packing is missing from the product.
\end{proof}

\subhead{Reading the connectivity from a matrix}
For the algorithms take $N$ represented over $\F_q$. Write $M=N^*$
for its dual, whose bases are the complements of bases of $N$.
A full row rank matrix for $M$ has as rows a basis of the nullspace
of the input matrix. Indeed, with $r$ the column rank in this new
matrix, for every $C\subseteq E$,
\begin{equation}\label{eq:null}
 R-r(E\sm C)=|C|-r_N(C).
\end{equation}
Both sides give the dimension of the dependencies supported on
$C$. This proves the assertion about bases. Identify labels with
their columns when taking spans. Deleting $X$ in $N$ keeps exactly
the dependencies vanishing on $X$. Thus in the dual we take the
other columns modulo the span of $X$, an operation called
\emph{contraction}. Its rank is $R-r(X)$. For an incidence matrix,
quotienting by an edge column identifies its endpoints, or simply
removes the edge if it is a loop.

Circuits of $N$ are the minimal nonempty supports of linear forms
on the dual columns. A nonzero form gives one exactly when its
zero columns span its kernel. Otherwise extend their span by columns
to a hyperplane, strictly decreasing the support. Conversely, only
scalar multiples vanish on the kernel, so a spanned kernel precludes
a smaller nonempty support. A matrix matroid is simple if it has no
zero columns and no pair of proportional columns.

Take a column basis $D$ of $M$ as units, with primal basis $E\sm D$. The support
of coordinate $i\in D$ is $G_i$, since the other units span the
kernel of this coordinate. Join positions $i,j$ when $G_i$ and $G_j$ meet.
This is Zhou's conflict graph \cite[Lemmas 3 and 5]{Zhou}. In a maximum
packing, the traces on $D$ are disjoint and nonempty. A singleton
trace $\{i\}$ forces $G_i$. For trace sizes $a_1,\ldots,a_{\pi}$ and
$u$ unused positions,
\[
 d=u+\sum_j(a_j-1).
\]
The unused positions and those in nonsingleton traces therefore cover
all conflicts and number at most $2d$. We can find a cover of size at
most $2d$ by trying increasing budgets and branching on an endpoint
of an uncovered edge. This costs $O^*(4^d)$ and polynomial space.
Alternatively the ends of a maximal matching give a cover of size at
most $4d$ in polynomial time.

Fix any cover $B$, of size $b$, and set $I=D\sm B$. Each column uses
at most one coordinate of $I$. Those supported on $B$ are the \emph{core}
labels. The others form disjoint groups $G_i$ for $i\in I$.
Rescale their columns to the form
\[
                  u_i+a_x\quad(x\in G_i),\qquad
           a_x\in\F_q^B,\qquad a_i=0 ,
\]
with $u_i$ the private basis unit. Rescaling preserves ranks and
supports. For $A\subseteq I$ put
\[
 X_A=\bigcup_{i\in A}G_i,\qquad
 \rho(A)=r(X_A)-|A|=\dim\langle a_x:x\in X_A\rangle .
\]
This excess rank is the rank of the offsets, by subtracting the private
units (compare \cite[(8)--(9)]{Depth}).

For any $O\subseteq I$ the complement of $X_O$ has dual rank
$R-|O|$, since it contains the remaining basis and uses no omitted
coordinate. Thus \eqref{eq:null} gives
\begin{equation}\label{eq:connect}
       \kappa_N(X_O)=r(X_O)+r(E\sm X_O)-R=\rho(O).
\end{equation}

\step{Fixed $j$}
With $b\le2d$, arrange the labels as leaves along a path, keeping
each group consecutive. Each cut splits at most one group, so the
dual spans intersect in at most $b+1$ dimensions (the cover and one
private coordinate). By \eqref{eq:null} this bounds $\kappa_N$,
so the branch-width, using $\kappa_N+1$, is at most $b+2$.
Hlin\v en\'y's finite-state method for monadic
second-order logic~\cite[\S\S6--7]{MSO} gives a qualitative
fixed-parameter algorithm for $f_j$ with $j$ fixed in the formula.
Use $j$ free sets for disjoint minimal dependent sets. Count choices
of the membership bits at the leaves. At each node sum products of
child counts according to the deterministic transition, then divide
the final accepting count by $j!$.

\subhead{Selecting groups}
We adapt the one-copy selection of
\cite[Lemmas~4--5 and Proposition~6(ii)]{Companion} to circuits,
using one representative per selected group. We use the rank bounds
to count all sizes and the deletion assertion to find a maximum in
the cycle algorithm.

\begin{lemma}\label{lem:selection}
In polynomial time given $B$ one can choose $L\subseteq I$ with
\[
        |L|\le d,\qquad s=\rho(O)\le |L|,\qquad O=I\sm L ,
\]
so every maximum packing contains $G_i$ for all $i\in O$.
The deletion $N\sm X_O$ has corank $b+|L|-s$ and deficit $d-s$.
\end{lemma}
\begin{proof}
For a packing write $p(Y)$ for the number of members meeting $Y$.
The loss $r(Y)-p(Y)$ is nondecreasing with inclusion. A new label
meeting a fresh member raises rank, as its form vanishes on every
previous label and is nonzero on the new one.

Fix a maximum packing. Call a group good when it is a member of the
packing and bad otherwise. For any sets $P$ of good and $J$ of bad
indices we claim
\begin{equation}\label{eq:loss}
       \rho(P)+|J|\le d,\qquad
       |J|\le \rho(P\cup J)-\rho(P).
\end{equation}
Every member meets $H=E\sm X_J$, since a circuit inside $X_J$ would
have zero core restriction and hence be a single group of $J$.
Compare the losses on $X_P$ and $H$ to get the first inequality.

For the second, install the groups of $J$ one by one, keeping those
already installed and $P$ intact. Let $S$ index these protected groups.
Require all other current members to meet the \emph{fixed} set $H$.
At the next index $i$, let $Y$ be the union of the $m$ members
meeting $G_i$, put $W=E\sm(Y\cup G_i)$ and set
$a=\rho(S\cup\{i\})-\rho(S)$. Since $X_S\subseteq W$, monotonicity of
loss and diminishing rank increments give
\[
 m\le r(W\cup G_i)-r(W)\le r(X_S\cup G_i)-r(X_S)=1+a .
\]
Replace the $m$ members by $G_i$. This gains at least $1-a$ members
unless $m=1+a$. In that case $r(W\cup H)\ge r(W)+m$ by the invariant
and the loss inequality before replacement. The private coordinate of
$G_i$ is absent from $W\cup H$, so
\[
 r(W\cup H\cup G_i)\ge r(W)+m+1>r(W\cup G_i).
\]
Choose a label of $H$ outside $\langle W\cup G_i\rangle$ and extend
that span to a column-spanned hyperplane avoiding the label, by
extending a basis together with the label. Its complementary support
is a circuit in $Y\sm G_i$ meeting $H$. Adding it gives the required
gain and preserves the invariant. The total guaranteed gain
$|J|-\rho(P\cup J)+\rho(P)$ is nonpositive by optimality.

\step{Independent representatives}
Choose one offset from each group of a largest possible subfamily $L$
so that the chosen offsets are independent. For the good and bad parts
$P,J$ of $L$, independence gives $|P|\le\rho(P)$. The first inequality
in \eqref{eq:loss} now gives $|L|\le d$. We describe the search because
the certificate at termination matters. This is Rado's independent
transversal problem~\cite{Rado}. We use matroid intersection
\cite{Edmonds} with augmenting paths~\cite{AD,Lawler} for the linear
matroid and the partition matroid allowing one choice per group.

Start empty. Search from all unrepresented groups. At a reached group
inspect each unchosen offset. If independent of the current representatives
it ends a successful path. Otherwise draw arcs to the owners of all
representatives with nonzero coefficient in its expansion, recording
the offset on each arc. Along a shortest successful path add the last
offset, then work backwards, replacing each arc's target representative
by its recorded offset. The original expansion still holds when used,
since an earlier expansion involving a later removed representative
would give a shortcut. Its nonzero target coefficient ensures independence
after replacement. This increases the number represented by one.

At failure the reached represented groups $T\subseteq L$ have
representatives spanning all offsets of $T\cup O$. In particular
\begin{equation}\label{eq:tight}
      |T|=\rho(T)=\rho(T\cup O),\qquad s\le |T|.
\end{equation}
No independent transversal can use more than $|T|$ groups from
$T\cup O$, so $L$ is maximum. There are at most $|I|$ augmentations,
each using polynomially many linear algebra operations.
Now split $T\cup O=P\od J$ by goodness in any maximum packing. By
\eqref{eq:loss}, \eqref{eq:tight} and independence,
\[
   |J|\le\rho(T)-\rho(P)\le |T|-|T\cap P|=|T\cap J|.
\]
Thus every omission is good. Appending the omissions bijects the maxima,
and the dual rank drops by $r(X_O)=|O|+s$ under primal deletion.
Thus the new deficit is $(R-|O|-s)-(\pi-|O|)=d-s$.
\end{proof}

\step{The split used for counting}
For the full distribution move the positions of $L$ into the core,
including \emph{all} their labels. Its dimension is now $h=b+|L|$,
and the still private groups have joint offset rank $s\le d$. The
branching cover gives $h\le3d$. For these two dimension bounds alone one
can simply take an independent partial transversal greedily in one
pass. The first inequality of \eqref{eq:loss} still bounds its size, and
every skipped group is spanned. The stronger search is needed here only
to justify deletion.

%% file: field.tex
\heading{Counting over a fixed field}\label{sec:field}

Consider any split as above, with core space $V=\F_q^h$ and private
groups indexed by $I$. Write
\[
 W=\langle a_x:x\in X_I\rangle,\qquad
 s=\dim W,\qquad p=|\{a_x:x\in X_I\}|.
\]
By \eqref{eq:connect}, $s$ is precisely the connectivity of
$X_I$. We have $s\le p\le n$. Repeated offsets count once in $p$ only.

\begin{proposition}\label{prop:field}
The full polynomial can be computed in polynomial space in either time
\[
 O^*\big((2q-1)^h q^{s^2/4+O_q(s)}\big),\qquad
 O^*\big((2q-1)^h (p+1)^{O_q(s)}\big).
\]
\end{proposition}

A circuit form consists of its restriction to the core and one scalar
per private group. Once we know how several forms act on $W$, each
group can choose its scalars locally to avoid overlaps. The obstacle
is that the zero columns of \emph{each} form must span a hyperplane.
We first give a tool for counting disjoint supports. Then we reduce
the remaining rank tests to a common subspace of $W$. A basis of
actual differences will let us pay for its dimension just once
across all tests.

\subhead{Disjointness on a column basis and on all labels}
On the core identify a form with its vector $v$ of values on an ordered
basis of actual columns. Let $w(v)$ count its nonzero basis values and
$w_0(v)$ all its nonzero core labels. Write $v\preceq u$ when
$v_i\in\{0,u_i\}$ for every coordinate. Suppose each nonzero vector has
a polynomially computable list of at most polynomially many candidate
records, each uncoloured or bearing one of $j$ colours. We want disjoint
subsets of these records, using each colour once, with weight $t$ per
record. For their sum $u$ we may apply a final weight $D_u(t)\in\Z[t]$
of polynomial degree, with its full coefficient list computable in
polynomial bit time.

For a mask $A\subseteq[j]$, allow the uncoloured records and colours
in $A$. For $z\in V^*$ form the product over allowed records, writing
$\epsilon=1$ for a coloured record and $0$ otherwise,
\[
 P_{A,z}=\prod_{v\preceq z}
       (1+t\,y^\epsilon \xi^{w(v)}x^{w_0(v)}).
\]
Use one factor per record, even for coincident vectors. The desired
aggregate is
\begin{equation}\label{eq:core}
 \sum_{A\subseteq[j]}(-1)^{j-|A|}
 \sum_u D_u(t)
 [y^j \xi^{w(u)} x^{w_0(u)}]
 \sum_{z\preceq u}(-1)^{w(u)-w(z)}P_{A,z}.
\end{equation}
The mask sum enforces all colours, and degree $j$ enforces one of each.
For fixed $u$, unused positions of its basis support cancel in the
inner sum. Once that support is covered, degree $w(u)$ forces every
position to occur exactly once. The chosen vectors therefore sum to
$u$. At each label the number of nonzero summands is at least the
nonzero indicator of their sum, with strict inequality whenever there
are two or more hits, even if they cancel. Thus degree $w_0(u)$
enforces disjointness everywhere. Conversely a disjoint choice survives
once at its own sum. This is the two-weight argument of
\cite[\S\S4.2--4.4]{Companion}, with masks and a final weight.

For each mask, loop over $z$ first. Build $P_{A,z}$ by visiting its
$v$'s and then use it for every $u\succeq z$ before discarding it.
The two successive pair loops each have $(2q-1)^h$ visits in total,
since one coordinate admits $1+2(q-1)$ comparable pairs. Truncate the
degrees in $(t,y,\xi,x)$ at $(h,j,h,n)$ before applying $D_u$. Each
record has positive basis weight, so at most $h$ can be selected
and the answer is zero for $j>h$. This gives polynomial
space and time $O^*(2^j(2q-1)^h)$. Alternatively, in time
$O^*(2^j q^h)$ and space $O^*(q^h)$, initialize each vector with its own
factors. For each coordinate multiply each nonzero-coordinate entry by
its zeroed neighbour. This extends the product order one coordinate
at a time. The same passes with subtraction implement the inner signs
in \eqref{eq:core}.

\subhead{Forms and zero columns}
A form vanishing on $V$ gives a circuit precisely for a single whole
group. Call these circuits \emph{pure}. Every other circuit has nonzero
core form $f$. It must have a zero in each private group, since otherwise
its support contains a whole group as well as a core hit. Choosing one
such zero as a pivot eliminates that private coordinate. The rank of the
zero columns is exactly
\begin{equation}\label{eq:pivot}
 |I|+\dim\big\langle\,\text{core zeros},\
      a_x-a_y \text{ for zeros }x,y\text{ in the same group}\,\big\rangle .
\end{equation}
The pivot choices carry no multiplicity. The span in $V$ must equal
$\ker f$.

If $f|_W=0$, the private values must all be zero. These \emph{core-only}
records are normalized at the first occupied core basis position and
tested by adjoining $W$ to the core zeros in \eqref{eq:pivot}.
The remaining \emph{crossing} forms have $\lambda=f|_W\ne0$ and are
normalized at the first nonzero value on a basis of $W$ drawn from
the offsets. Each convention picks one form per circuit of its kind.

Let $j$ now count just the crossing circuits. List their restrictions
in order as the rows $\lambda_1,\ldots,\lambda_j$ of a matrix $\Lambda$
on this basis of $W$, allowing equal rows and the empty list. Each column of $\Lambda$
has at most two nonzeros, since it records the difference of evaluations
on two actual labels $u_i+a_x,u_i$, each hit at most once. A column
basis touches every row. Consequently
\begin{equation}\label{eq:lists}
 j\le \min\{h,2\rk\Lambda\}\le 2s,\qquad
 \#\text{ lists at }j\ \le (1+j(q-1))^{2s}.
\end{equation}
Enumerate the possible columns and check normalization. The bound by
$h$ follows from disjoint nonempty core basis traces.

In group $i$ put $g(x)=\Lambda a_x$ and let $z$ be the vector of the
$j$ private values at $u_i$. Call $z$ admissible if each $g(x)+z$ has
at most one nonzero and every row has a zero somewhere in the group.
These conditions impose disjointness and supply the pivots.
Since $g(i)=0$, only $1+j(q-1)$ shifts need testing. Let $Z_i$ be
the set of admissible shifts. Drop a list with an empty $Z_i$. Give
a shift weight $w_i(z)=1+t$ if all evaluations in the group vanish,
and $1$ otherwise. This accounts for the optional pure circuit.

\begin{lemma}[Variable groups]\label{lem:fibres}
When $|Z_i|>1$, at most two rows are active, meaning that their shift
coordinate varies. Every other row misses the group. For each active
row its zeros form a fibre of the \emph{simultaneous} map $g$.
\end{lemma}
\begin{proof}
If two shifts differ only at row $k$, the images lie on that axis.
Indeed a nonzero off the axis would require two different cancellations
at $k$. The image is nonconstant by the zero requirement, so a shift
on another axis is impossible. Otherwise two shifts $z,z'$ have their
nonzeros at distinct rows $k,l$. An image must be within Hamming
distance one of both $-z$ and $-z'$, leaving just $0$ and $-z-z'$.
Both occur, again by the zero requirement, and only $z,z'$ are possible.
In each case the stated description follows.
\end{proof}

For row $k$ let $F_k\le W$ be the sum of the difference spans in
\eqref{eq:pivot} from groups with just one shift and from variable
groups where $k$ is inactive. Denote the remaining contribution from
group $i$ by $Y_{ik}(z)$, taking it to be zero unless $k$ is active
there. Put
\[
 T=\langle a_x-a_y:x,y\text{ in one variable group},\ g(x)=g(y)\rangle,
 \qquad a=\dim T .
\]
Then $Y_{ik}(z)\le T\le\ker\Lambda$ in $W$, so $a\le s-j/2$.
Choose a basis of $T$ from these \emph{generating pairs}, recording
the group and labels. Its crucial property is that the two recorded
labels have equal simultaneous evaluations under any admissible shift. Thus their
difference belongs to the zero differences for all rows except possibly
one, and the exception must be one of at most two active rows of that
group. An arbitrary linear combination need not have this property.
\subhead{Separating the rank tests by inversion}
Before summing the shifts, consider one choice $z_i$ per group.
For a lift $f$ of $\lambda_k$ let
\[
 D_k(f)=F_k+\langle x:x\text{ a core column with }f(x)=0\rangle,\qquad
 V_k=\sum_i Y_{ik}(z_i).
\]
Minimality is $D_k(f)+V_k=\ker f$. Since $V_k\le T\le\ker f$, this is
equivalent to the two tests
\begin{equation}\label{eq:quotient}
 D_k(f)+T=\ker f,\qquad (D_k(f)\cap T)+V_k=T .
\end{equation}
Indeed one may take the quotient by $D_k(f)$. The intersection is with
the \emph{sum} defining $D_k(f)$, as the two summands can supply a
direction of $T$ jointly.

We use the subspace M\"obius function~\cite[\S5, Example~2]{Rota}.
For $P\le T$ of codimension $c$ put $\mu(P,T)=(-1)^c q^{\binom c2}$. Then
\begin{equation}\label{eq:mobius}
       \sum_{U\le P\le T}\mu(P,T)=\ind{U=T}.
\end{equation}
Let \(\gb{m}{i}\) count $i$-spaces in dimension $m$, equivalently
codimension-$i$ spaces by duality. Splitting by containment in a
fixed hyperplane gives
\(\gb{m}{i}=\gb{m-1}{i}+q^{m-i}\gb{m-1}{i-1}\),
since in the second case an outside vector with fixed last coordinate
is chosen modulo the intersection. Induction gives
$\sum_i \gb{m}{i}(-1)^i q^{\binom i2}x^i
=\prod_{\ell=0}^{m-1}(1-q^\ell x)$.
Use $m=\dim(T/U)$ and $x=1$.

For a tuple $\mathbf P=(P_1,\ldots,P_j)$ of subspaces of $T$ compute
$C_{\Lambda,\mathbf P}(t)$ by \eqref{eq:core} with $D_u(t)=1$.
Allow the core-only records without colours. For colour $k$ allow the
lifts $f$ passing the first test of \eqref{eq:quotient} and satisfying
$D_k(f)\cap T\le P_k$. The contribution for this ordered list is
\begin{equation}\label{eq:master}
 \sum_{\mathbf P}
 \left(\prod_{k=1}^j\mu(P_k,T)\right)
 C_{\Lambda,\mathbf P}(t)
 \prod_{i\in I}
 \left(\sum_{\substack{z\in Z_i\\ Y_{ik}(z)\le P_k\ \forall k}} w_i(z)\right).
\end{equation}
For fixed lifts and shifts, summing over $P_k$ enforces the second
test of \eqref{eq:quotient} by \eqref{eq:mobius}. All disjointness
and pure choices are already accounted for. Sum \eqref{eq:master}
over the lists of length $j$ and divide that sum by $j!$, then sum
over $j$. The crossing circuits in a packing are distinct. Their
$j!$ assignments to ordered colours are counted even when restrictions
coincide. This also handles $j=0$ and the empty packing.

\begin{example}\label{ex:four}
Take core labels $e_1,e_2$ and one group $u,u+e_1+e_2$ over $\F_2$.
The four columns sum to zero and any three are independent. The primal
is the cycle matroid of four parallel edges, so its circuits are the
six pairs. The two coordinate forms on the core have the same nonzero
restriction to $W=\langle e_1+e_2\rangle$. Each gives two crossing
circuits by choice of shift. Taking both forms together gives two
disjoint pairings, since their shifts must differ. In the ordered sum
each pairing occurs twice, although the two rows of $\Lambda$ coincide.
The core-only pair with the pure pair gives the third pairing.
Thus $F=1+6t+3t^2$.
\end{example}

\step{How many tuples}
For a nonzero term of \eqref{eq:master}, take any contributing core
choice and one allowed shift per group. Each recorded basis vector of
$T$ lies in every $P_k$ except possibly one, since each row killing
both labels contributes their difference to $F_k\cap T$ or to
$Y_{ik}$. Mark the \emph{actual absence} from the spaces, choosing no
mark or one of the at most two candidate rows. These marks describe
containment, independently of which witnessing shifts were taken.

There are at most $3^a$ patterns. If row $k$ has $m_k$ marks, then
$P_k$ contains all basis vectors except possibly those $m_k$. Enumerate
subspaces in the corresponding $m_k$-dimensional quotient and lift,
rejecting any that contain a marked vector. Every required tuple occurs
once. By reduced echelon bases an $m$-space has at most
$2^m q^{m^2/4}$ subspaces, since for rank $i$ at most $i(m-i)$ entries
are free given the pivots. As $\sum_k m_k\le a$, at most
$6^a q^{a^2/4}$ attempts suffice, up to polynomial factors. Finally
\[
 \frac{s^2-a^2}{4}\ge \frac{sj}{8},\qquad
 \sup_{j\ge0}\left(2\log_q(1+j(q-1))-j/8\right)<\infty .
\]
This absorbs \eqref{eq:lists} into $q^{s^2/4+O_q(s)}$ after multiplication
by the tuple bound. This includes the cost of the $2^j$ colour masks.

\subhead{When few different offsets occur}
An alternative to \eqref{eq:master} uses the same recorded pairs.
For each, guess the actual common hit of its two labels, either none
or an active row. Filter the shifts locally for agreement. For row $k$
start a span $J_k$ at $F_k$ plus all recorded basis vectors whose guess
is \emph{not} $k$. These directions are guaranteed zero differences.
If $m_k$ guesses name $k$, at most $m_k$ further independent directions
from $T$ can be added. Again $\sum_k m_k\le a$.

Order the pool of at most $p^2$ distinct differences of offsets.
For row $k$, a pool vector is present if it occurs as a difference
of two zeros in a group where $k$ is active. These vectors span $V_k$.
In pool order, greedily adjoin each present vector that increases
$J_k$ (compare the least generators in \cite[\S3.1]{BK}).
Guess just the increasing vectors, in order for each row.
They determine the final spans and the following tests.
\begin{enumerate}
\item A nonguessed vector may occur only if it lies in the initial
span plus the earlier guessed vectors. Reject forbidden occurrences
locally when inspecting shifts. Check also that guessed vectors increase
rank as claimed.
\item Every guessed row-vector pair must occur. Enforce these at most
$a$ requirements by inclusion--exclusion. For each subset of the
requirements, forbid the corresponding pairs in every group.
\end{enumerate}
Induction through the pool shows these tests are necessary and sufficient
for the guessed greedy lists. In each signed term the shifts sum
independently with the weights $w_i$. Use \eqref{eq:core} with the test
that the final $J_k$ and the core zeros of a lift span its kernel.
The initialization added only guaranteed directions, so this is exactly
\eqref{eq:pivot}. Every valid choice has one hit pattern and one greedy
list per row. Pad each row to $m_k$ entries with trailing blanks only.
There are at most $(1+p^2)^a$ pool lists per hit pattern and at most
$2^a$ presence masks per choice.
Including \eqref{eq:lists}, this costs $(p+1)^{O_q(s)}$ in total,
since $j\le2s$ and $s\le p$.
For $s=0$ the groups simply give the factor $(1+t)^{|I|}$.

\step{Resources}
Both procedures enumerate one list, basis, tuple or guess, mask and
product at a time. Row reduction and local tests have polynomial cost.
Core coefficients before inversion count choices of at most $h$
records among at most $(j+1)q^h$. The group products have absolute
mass at most $(2(1+j(q-1)))^{|I|}$. Even bounding all M\"obius factors
by $q^{js^2/2}$ in product and summing absolute values over all
enumerated terms adds only polynomially many bits. The degrees and
number of integer slots in a current product are polynomial, and the
factorial divisions are exact. This proves Proposition~\ref{prop:field}.
With the split of Section~\ref{sec:structure}, $s\le d$ and $h\le3d$,
the cover search fits both time bounds in Theorem~\ref{thm:algorithms}.
The smaller running-time guarantee can also be obtained by interleaving
the two procedures.

%% file: cycles.tex
\heading{Cycles and repeated digons}\label{sec:cycles}

For cycles we can keep just one digon from each of a small number of
families. One or two other cycles can use edges of a retained digon.
The number of ways to lift them is the same in both cases.

\subhead{A representation of small rank}
Use the binary matrix for the dual of the cycle matroid, the
\emph{cographic} matroid. Its rows can be taken to be the indicators of the fundamental
cycles of a spanning forest, since their chord columns form an identity
and an even set in a forest is empty. Discard zero columns and keep
one copy of each nonzero column. This reflects inclusion and disjointness
of all supports, since zero labels never occur and equal labels occur
together. Thus expansion bijects packings and the rank is unchanged.
On the graph side this simplification contracts the discarded edges.
Indeed deletion in the dual contracts in the primal, and
\eqref{eq:null} shows the discarded set is a forest. Set aside the
resulting graph loops, say $\ell$ of them, including any original loops,
with a factor $(1+t)^\ell$. Each lowers both rank and optimum by one on
removal. Drop isolated vertices. The remaining graph $G_0$ is loopless
and has minimum degree at least three if nonempty, since a cut of size
one or two would give a zero column or two equal columns.

Designate any packing of $p_0$ cycles of $G_0$ as groups and write
$b=\beta(G_0)-p_0$. Their indicator forms are independent by disjointness.
The common kernel $K$ has dimension $b$. Taking one representative
column $u_i$ per group gives a complement to $K$, since the forms take
the identity matrix on these representatives. Every other group column
is $u_i+a_x$ with $a_x\in K$. Unused columns lie in $K$ and together
with the offsets span it. Here a basis of $K$ need not consist of
columns.

Replace each designated cycle by a star with a fresh centre and the
same incident vertices. This preserves the edge and component counts,
adds $p_0$ vertices and leaves minimum degree at least two, since an
old degree drops by at most half. The new cycle rank is $b$. With $c_0$
nonempty components the sum of degrees minus two per vertex is
$2(b-c_0)$. Hence at most $2(b-c_0)$ designated cycles have length
at least three. For $b=0$ the graph is empty.

A designated digon has columns $u_i,u_i+v$ with $0\ne v\in K$.
Contracting the representatives in the cographic matroid and simplifying
leaves a simple cographic matroid of rank $b$ containing every distinct
such $v$. It has at most $3b-3$ labels for $b\ge2$, and at most one
for $b=1$. Indeed the minor is again cographic by graph deletion and
contraction. Set aside graph loops, each using one rank. Each remaining
nontrivial connected component has minimum degree at least three, so
its edge count is at most three times its cycle rank minus three.
If there are only loops the bound follows directly.

For every direction $v$, keep one of its $m_v$ designated digons,
denoted $D_v$, omitting the other $m_v-1$. Keep all other labels.
Every omitted difference is still present, so the retained columns
span $K$ and the retained representatives. Their rank $r'$ satisfies
\begin{equation}\label{eq:cycrank}
 r'\le
 \begin{cases}
  0 & b=0,\\
  2 & b=1,\\
  6b-5 & b\ge2 .
 \end{cases}
\end{equation}

\subhead{Counting on the retained columns}
Use the following candidate records, with one record per indicated
binary form.
\begin{itemize}
\item Include the pure form of each designated cycle of length at least
three. Keep all pure designated digons out of the list.
\item For a form nonzero on $K$, require a zero on every retained group
and zero-column rank $r'-1$.
\end{itemize}
A form vanishing on $K$ originally gives a circuit exactly for one
whole group. A circuit form nonzero on $K$ must have a zero in every
group. Otherwise it contains that group's cycle, and equality is
impossible by uniqueness of the binary circuit form. The pivot argument
\eqref{eq:pivot} works with the unused zeros and within-group differences
in $K$ even without core basis labels.

If the restriction to $K$ kills $v$, both digon labels must be zero,
contributing $v$ to the zero span. Otherwise just one is hit, either
choice is possible, and no difference is contributed. Thus retaining
one copy gives exactly the same rank test after accounting for the
private pivots. This proves both necessity and sufficiency of the
second record test for a lift.

Use \eqref{eq:core} without colours, on a basis of the \emph{actual
retained columns}. At sum $u$ use the weight
\begin{equation}\label{eq:digons}
 D_u(t)=(1+t)^\ell
 \prod_v
 \begin{cases}
 (1+t)^{m_v} & \text{if $u$ vanishes on both labels of $D_v$},\\
 2^{m_v-1} & \text{otherwise}.
 \end{cases}
\end{equation}
Indeed the sum detects the union on the labels. If the pair is missed,
any subset of the $m_v$ pure digons may be taken. A hit precludes them
all. One hitting member has two choices on each omitted copy. Two
hitting members have two bijections to its labels. Choices on distinct
copies are independent, and restricting members other than the pure
digons leaves disjoint nonempty supports, so no ordering factor arises.
Testing only the value on $v$ would mistake two hits for none. Return to
Example~\ref{ex:four}, now designating two digons. They have the
same direction, and the two columns of the retained digon are
independent. Its pure pair has lost minimality. Selecting both
singleton records gives weight two, and the missed case gives
$(1+t)^2$. Together with the one-record terms this recovers
$1+6t+3t^2$.

\step{Obtaining the bounds}
Use a maximum packing after simplification, so $b=d$. To find it
without circularity use the cover search and Lemma~\ref{lem:selection},
then \eqref{eq:core} on the deletion of corank at most $3d$. Here the
records are all nonzero binary forms passing the ordinary hyperplane
test, and $D_u=1$. The largest positive degree gives the residual
optimum. To recover a packing of a given positive feasible size,
order the forms lexicographically. Binary search for the largest
threshold such that using only forms at least that threshold still
permits the size. The threshold form must occur. Fix it, restrict
to records disjoint from it and repeat at size one less. These are
polynomially many filtered aggregate calls, since thresholds are bit
strings of length at most $3d$. Append the forced groups.
The search, recovery and final transform in rank \eqref{eq:cycrank}
fit the two cycle bounds in Theorem~\ref{thm:algorithms}. Weights
\eqref{eq:digons} have polynomial bit cost.

\subhead{A polynomial-time weighted reduction for one cycle}
For later use we also need a small \emph{graph} without first computing
an optimum. Take a depth-first forest of $G_0$. Each chord joins an
ancestor to a descendant, since otherwise the earlier search would
discover the other endpoint before returning. Identify each tree edge
with its child. The nonempty paths of the chords are then vertical
vertex paths, with conflicts precisely at intersections. Process them
in decreasing depth of their highest vertex. Every still present
neighbour of the next path contains its highest vertex. The neighbours
form a clique, so some maximum disjoint subfamily contains this path
by exchanging out at most one neighbour. Keep it and remove its closed
neighbourhood, continuing to exhaustion. This is the depth-first
specialization in \cite[\S7.1]{Companion}, in the path intersection
setting of \cite{Tarjan,Gavril,GJ}. The complementary cover is minimum
on this basis, so $b\le2d$.

Use the kept fundamental cycles as the designated packing above.
The retained representation is cographic for a graph $H$ obtained by
contracting the tree edge of each omitted digon and deleting its chord,
now a loop. In the fundamental-cycle matrix this removes both columns
and their private row. The remaining chord units are a basis. In
particular every pure retained group is still fundamental. The graph
is loopless. No retained forest edge becomes a loop. If a cover chord
loses a path edge, it also uses the tree edge of the same retained
direction, since the direction records precisely the cover paths
through the edge. Other designated paths are untouched. Simplicity of
the cographic restriction gives minimum degree at least three after
removing isolates. By \eqref{eq:cycrank},
\[
           |V(H)|\le24d,\qquad |E(H)|\le36d .
\]

\begin{corollary}\label{cor:weighted}
In polynomial time one can form $H$ and nonnegative integers $c_e$
with $\sum_e c_e\le |E(G)|$ such that
\begin{equation}\label{eq:weighted}
 f_1(G)=\ell+\sum_v(m_v-4^{m_v-1})
       +\sum_{C\text{ cycle of }H}2^{\sum_{e\in C}c_e}.
\end{equation}
\end{corollary}
\begin{proof}
Set $c_e=m_v-1$ on both labels of $D_v$ and zero elsewhere.
For a cycle other than a pure designated digon each hit uses one
edge and gives the lift count in \eqref{eq:digons}. A pure designated
digon gets weight $4^{m_v-1}$ and should count $m_v$ times. Correct
just these cycles, including in the sum any other digons of $H$.
\end{proof}

The annotations take $O(\log(|E(G)|+2))$ bits each. The example in
Section~\ref{sec:intro} precludes bounding even the answer length by
$d$ alone. Enumerating edge subsets of $H$ already gives an elementary
single-exponential algorithm for the scalar.

%% file: bonds.tex
\heading{Bonds and partitions}\label{sec:bonds}

For the bond polynomial use the binary incidence representation of
$M$, now \emph{graphic}. In the split for Proposition~\ref{prop:field},
contract the private units, restrict to the remaining labels of the
private groups and simplify. The columns before simplification are
their offsets. The resulting simple graphic minor has rank $s$ and
at most $\binom{s+1}2$ labels, by summing this bound over connected
components of positive rank. Thus $p\le 1+\binom{s+1}2$, allowing
for zero. The second algorithm gives the asserted time
$O^*(2^{O(d\log(d+2))})$ for all coefficients.

We give a different algorithm for $f_1$. In a connected graph a
nonempty cut is a bond exactly when both shores induce connected
graphs. A disconnected shore yields a smaller cut, whereas two
connected shores force every cut contained in their cut to be empty
or the whole cut. The unordered shores are unique, since the cut and
one vertex bit determine all other bits by following edges.
Thus on connected simple graphs $f_1$ is the coefficient $q_2(G)$
of the partition polynomial of Simon, Tittmann and
Trinks~\cite[\S4, pp.~5--6]{STT}. For prescribed vertices $s,t$,
Yeh~\cite[\S3.2, Algorithm~1]{Yeh} counts the bonds separating them
by cut size.

\subhead{Few vertices suffice to meet every edge}
Simplify parallel edges and delete loops. Every cut of the simplified
graph expands uniquely, preserving inclusion and disjointness. The
corank stays the same. A bridge is a singleton bond, excluding it from
every other bond. Removing it separates two graphs whose bonds, together
with that singleton, give all bonds of the component. Indeed a cut in
either part extends across the bridge without cutting it. Thus the
optima add with one extra for the bridge and the deficits add. It suffices
to treat a simple connected bridgeless graph with edges, using its own
deficit $d$.

There is a vertex cover of size at most $2d$. Here is the bag argument
from \cite[\S7.3, Lemma~14]{Companion}, after Caprara, Panconesi and Rizzi
\cite{CPResa,CPR}. A largest packing of nonempty cuts has size $\pi$
since each cut contains a bond. Root at any vertex and take such a
packing minimizing the sum of sizes of the shores avoiding the root.
If two such shores $S,T$ overlap without containment, replace them by
$S\sm T,T\sm S$. No edge joins the differences or joins the intersection
to the exterior of the union, since it would be cut twice. Thus the
new cuts are disjoint with the same union and are nonempty by
connectedness. This contradicts minimality.

Order the laminar shores by inclusion, adjoining the whole vertex set
as root. The bag at a node is its set minus its children's sets.
The root bag contains the root vertex. An empty nonroot bag would
force an edge crossing its shore to cross a child's shore too.
The tree distance between endpoint bags of an edge counts the cuts
using it, hence is at most one. There are $\pi+1$ nonempty bags,
with total excess of sizes over one equal to $d$. Two singleton bags
cannot be joined by a graph edge. It would be the sole edge crossing
their tree split, a bridge. Thus the nonsingleton bags give the cover,
which we may find without the tree by the same branching as before.

\subhead{Counting connected shores}
For a partition $P$ of a nonempty terminal set let $b(P)$ count its
blocks, set $\mu(P)=(-1)^{b(P)-1}(b(P)-1)!$, and let $E_P(A)$ indicate
that a nonempty set $A$ lies in one block. Write $P\ge P_0$ for
coarsening. Partition inversion~\cite[p.~359, Proposition~3]{Rota} gives
\begin{equation}\label{eq:partition}
 \sum_{P\ge P_0}\mu(P)=\ind{b(P_0)=1}.
\end{equation}
Indeed count maps from the $b(P_0)$ blocks to $x$ colours by their
equality partitions and compare linear coefficients in
$x^{b(P_0)}=\sum_{P\ge P_0} x(x-1)\cdots(x-b(P)+1)$.

Fix a cover $U$ of size $p\le2d$. A shore avoiding $U$ must be a
single vertex. Test these choices directly. For the rest, split $U$
into two nonempty sides, putting a fixed terminal on the first to avoid
doubling. Each outside vertex has to join a side containing a neighbour.
On that side it joins all its neighbours there as one hyperedge.
Consequently each side must become connected on its terminals, including
those initially isolated. Start a partition on each side by merging
the endpoints of internal edges and all hyperedges of forced vertices.
Denote these lower partitions by $P_0,Q_0$.

For a flexible vertex $i$ let $A_i,B_i$ be its two nonempty neighbour
sets. By applying \eqref{eq:partition} to the component partitions
after each assignment, the split contributes
\begin{equation}\label{eq:onebond}
 \sum_{P\ge P_0,\ Q\ge Q_0}\mu(P)\mu(Q)
           \prod_i\big(E_P(A_i)+E_Q(B_i)\big).
\end{equation}
Crucially, the two tests are alternatives.

While some factor has neither test guaranteed by the current lower
partitions, branch on its first test. In the true branch merge $A_i$.
In the false branch forbid $A_i$ to lie in one final block and merge
$B_i$. Each contributing pair belongs to exactly one branch. Retain
\emph{all} factors. Inconsistent prohibitions give zero. Each branch
reduces a lower block count.

At a leaf write each factor as one plus an optional test on a single
side, choosing one guaranteed summand even if both hold. The two
sums separate. On either side contract the lower blocks to $l$ items,
mapping every test and prohibition to its image. Give a nonempty
block $S$ weight $w(S)=0$ if it contains a forbidden set, and otherwise
$w(S)=2^{e(S)}$ where $e(S)$ counts the optional tests contained in
$S$. This works since a nonempty test belongs to at most one block.
For $b$ final blocks the weighted partition sum before applying $\mu$
is
\[
 \frac{1}{b!}\sum_{T\subseteq[l]}(-1)^{l-|T|}
 [x^l]\left(\sum_{\varnothing\ne S\subseteq T}w(S)x^{|S|}\right)^b .
\]
Coverage follows by inclusion--exclusion and disjointness by total
size, as in \cite{BHK}. Remove the ordering by the displayed division,
multiply by $(-1)^{b-1}(b-1)!$ and sum over $b$.

The nested subsets take $O^*(3^l)$ time and polynomial space. Products
of polynomially many weights and factorials, even summed over all
branches and subsets, have polynomial bit length. For $l_1,l_2$ current
lower block counts the potential
\[
           3^{l_1}(3/2)^{l_2}+3^{l_2}(3/2)^{l_1}
\]
dominates the leaf cost $3^{l_1}+3^{l_2}$ up to a polynomial factor.
One child decreases $l_1$ and the other decreases $l_2$, so the child
potentials sum to at most the parent's by $1/3+2/3=1$. Summing over splits of $U$ gives
$O^*((9/2)^p)$ time besides the cover search. Depth-first traversal
uses polynomial space. This completes Theorem~\ref{thm:algorithms}.
In Section~\ref{sec:shores} two disjoint bonds will instead give
a factor $1+E_P(A_i)E_Q(B_i)$.

%% file: encoding.tex
\heading{Encoding a count in one circuit}\label{sec:encoding}

In our reductions disjoint local circuits form the unique maximum,
yet a single circuit can encode a global object. For matrices we go
beyond the incidence representation of graphs to control both $d$
and the length while supplying the deletion certificate.

Our source is the number of satisfying assignments of a CNF with
$m$ clauses of width at most three, with variables explicit. This is
a complete source for $\Pclass$. A polynomial-time verifier on guess
bits can be unrolled into a polynomial-size Boolean circuit, by writing
successive configurations with local transition gates. Clauses of
width at most three enforce each fan-in-two AND, OR or unary NOT gate
by its truth table, with the output pinned true. Each accepting guess
extends uniquely. Conversely, guessing an assignment suffices.

Write $L$ for source bit length. Renumber the $v\le3m$ occurring
variables after parsing, restoring a factor $2^w$ for $w$ free bits.
An empty clause or a formula without clauses is immediate. On such
branches a one-query reduction can ignore the answer to a fixed valid
query. Likewise all small exceptional cases in asymptotic reductions
can be handled directly.

\begin{lemma}[Signed extraction]\label{lem:digit}
Suppose $S=\sum_i a_i Z^i$ with integer coefficients, nonnegative
exponents, $Z\ge2$ integral and $\sum_i |a_i|<Z/2$. Then $a_h$ is the
centred residue modulo $Z$ of the nearest integer to $S/Z^h$.
\end{lemma}
\begin{proof}
The lower terms contribute less than $1/2$ in absolute value, the
higher ones give a multiple of $Z$, and $|a_h|<Z/2$.
\end{proof}

\subhead{Spanning subsets as the leading digit}
In a list $v_1,\ldots,v_u\in\F_q^r$, count subsets of \emph{positions}
spanning the specified ambient space. When the list spans, this is the
Tutte evaluation $T(1,2)$ of its column matroid, by the subset expansion.
If the list has smaller rank the required answer is zero.

Take a core of dimension $D=r+1$. Its labels are the markers
\[
 Y=\{e_i:1\le i\le D\}\ \cup\
   \{e_j-ce_1:2\le j\le D,\ c\in\F_q\sm\{0,1\}\}.
\]
Up to scalar the unique form nonzero on every marker is
$\lambda=(1,\ldots,1)$. Indeed all coordinates must be nonzero and all
ratios to the first must equal one. Set
\[
 p=(D+u)\lceil\log q\rceil+2,\qquad g=u+p|Y|.
\]
Build a dual matrix with $g$ private groups as in
Section~\ref{sec:structure}, each with a fresh unit and the following
offsets.
\begin{itemize}
\item For each $y\in Y$ take $p$ pairs with offsets $0,y$.
\item For position $i$ take one triple with offsets
$0,e_1,\bar v_i$, where $\bar v_i=(-\sum_j v_{ij},v_i)$.
\end{itemize}

All groups are primal circuits. Each other circuit has a nonzero core
form and hits a core unit. It blocks all $p$ pairs for that unit, since
the two evaluations differ. Circuits packed together must hit distinct
units when one is chosen per such circuit. Thus all groups form the
unique maximum and $d=D$. This argument even works with just three
pairs per unit. If the list has no zero vectors, the dual is simple.
Its markers are pairwise nonproportional, and the private coefficient
one separates distinct offsets within each group. Repeated positions
have different private units.

Normalize a nonzero core form $f$ up to scalar, and let $w(f)$ count
the markers it hits. A hit permits two private values on each associated
pair, with a zero pivot and no zero difference. A miss permits just
one, contributing a direction already among the core zeros. Let $c_f$
count the choices of values on triples giving a zero in each and
passing \eqref{eq:pivot}. Then
\begin{equation}\label{eq:high}
 f_1-g=\sum_f c_f\,2^{p w(f)},\qquad
      \sum_f c_f\le q^{D+u}<2^p .
\end{equation}
Hence flooring $(f_1-g)/2^{p|Y|}$ gives $c_\lambda$.
At $\lambda$ the triple values before a shift are $0,1,0$.
A shift of zero adds the direction $\bar v_i$ and a shift of $-1$
adds none. These are the only choices. As $v\mapsto\bar v$ is an
isomorphism onto $\ker\lambda$, the test is exactly spanning.

\step{A supplied deletion certificate}
We certify one run in the standard dual basis. A column's \emph{incidence}
is its support outside the current cover. Both scans in
\cite[\S2.3 and Appendix~A]{Companion} can retire any even incidence
of size at least two. Add all its positions to the cover and erase
them from every incidence.

Start with one shifted column per core unit, the sum of that unit
and a private unit. These size-two incidences are disjoint, so each
stays intact until taken. Two packed circuits hitting the two positions
separately would both hit their sum. Fix a maximum packing. Each
step removes two positions and touches at most one trace. Thus the
number of remaining positions minus the number of untouched traces
starts at $d$ and drops by at least one per step.

Only private positions remain, at most one per column. For $L$ in
Lemma~\ref{lem:selection} take a second pair per unit. Their unit offsets
give direct augmentations and span all remaining offsets. Omitted
third pairs reach all owners at failure. Thus
\[
              b=2d,\qquad |L|=|T|=s=d .
\]
This run meets both cover limits at budget $d$ ($2d$ in binary,
$\lfloor7d/3\rfloor$ in general) and the one-copy limit $|L|\le d$.
The omitted third pairs span the original core by differences.
Contracting the omissions in the dual leaves only loops and $2d$
independent parallel classes, one per first or second pair. Thus
the primal deletion polynomial is exactly $(1+t)^{2d}$.

\subhead{Selecting graphs of linear maps}
We use two lists of vectors in $\F_q^r$, called legal and forbidden,
and seek subspaces hitting exactly $h$ legal positions and no forbidden
ones. Replicate each legal position $t_0$ times and each forbidden
position $(h+1)t_0$ times, where
\[
               t_0=4(r+1)^2\lceil\log q\rceil,\qquad Z=2^{t_0}.
\]
For a subspace $U$ write $\ell(U),b(U)$ for its original hit counts
in these lists. Apply \eqref{eq:mobius} to each subset span and exchange
the sums. The number of spanning subsets in the replicated list is
\begin{equation}\label{eq:subdigit}
 S=\sum_{U\le\F_q^r}(-1)^{c_U}q^{\binom{c_U}2}
             Z^{\ell(U)+(h+1)b(U)},\qquad c_U=\codim U .
\end{equation}
There are at most $q^{r^2}$ subspaces by padded generating matrices,
so the total absolute weight is at most $q^{3r^2/2}<Z/2$. Use
Lemma~\ref{lem:digit} at degree $h$. Only the required subspaces
contribute. When they have common codimension $c$, divide the signed
digit by $(-1)^c q^{\binom c2}$. The floor in \eqref{eq:high} would
be wrong here. Two independent legal vectors in dimension two with
no forbidden vectors give $S=(Z-1)^2$, whose quotient by $Z^2$
rounds to one but floors to zero.

\step{Three literal positions}
Pad short nonempty clauses to triples by repetition and deduplicate
clauses, leaving $m'\le(2v)^3$. Split the variables into
$l=\lceil v/a\rceil$ blocks of $a$ bits with padding bits fixed to
zero. In a horizontal space of dimension $h=3l$ take a unit $e_{ij}$
for each block $i$ and position $j\in\{1,2,3\}$. Use three separate
vertical summands $V_j\cong\F_q^a$, so $r=h+3a$. For every allowed
block word $x$ make
\[
                 e_{ij}+x^{(j)}
\]
legal, where $x^{(j)}$ is its Boolean word in $V_j$. Forbid the following.
\begin{enumerate}
\item All nonzero vertical vectors.
\item For each block, sums of two legal vectors at positions $1,2$
or $1,3$ with different words.
\item For each clause, sums of three legal vectors, one from the block
and position of each literal, with each word falsifying its literal.
\end{enumerate}
Avoiding (i) makes horizontal projection injective. Hitting $h$
legal positions then forces exactly one per unit and gives the graph
of a linear map on the whole horizontal space. Each tested sum lies
in this graph exactly when all its specified words were chosen, since
the vertical summands are distinct. This works for repeated variables
and even repeated literals in a clause. Tests (ii) impose consistency
and (iii) exclude unsatisfied clauses. Thus we have one graph per
satisfying assignment, of codimension $3a$. All list entries are
nonzero. Keep every algebraic position, including repetitions.

\step{Lengths and bit costs}
With $u$ the replicated length, the construction has
\begin{align}
 d&=3l+3a+1,\qquad |Y|=(q-1)d-(q-2),\nonumber\\
 u&=O_q\big(d^3(m'+l+1)q^{3a}\big),\nonumber\\
 n&=3u+(2p+1)|Y|=O_q\big(d^4(m'+l+1)q^{3a}\big).
 \label{eq:length}
\end{align}
Indeed before replication there are $O(l2^a)$ legal positions,
at most $q^{3a}$ vertical tests, $O(l2^{2a})$ disagreement tests and
at most $m'2^{3a}$ clause tests. A dual in basis form $[I\ A]$ gives
a primal $[-A^{\mathrm T}\ I]$, with column order restored. Either
dense matrix costs $O_q(n^2)$ bits. Construction and decoding take
polynomial time in $L+n$, including the exponents written as shifts,
integer divisions and all annotations. A scalar $f_1$ needs at most
$n+1$ bits.

Two block choices will matter.
\begin{enumerate}
\item With $a=\lceil\sqrt v\rceil$ we get $d=\Theta(\sqrt v)$ and
$\log n=(\tfrac12\log q+o(1))d$, using the vertical list also for the
lower estimate. This costs $2^{O_q(\sqrt v)}$ after parsing.
\item With $a=\max\{1,\lfloor(\log_q(v+2))/3\rfloor\}$ we get
$d=\Theta_q(v/\log(v+2))$.
Thus $n=O_q(d^8\log^4(d+2))=O_q(d^9)$.
This gives the polynomial metric reduction in
Theorem~\ref{thm:hardness}(i). Even $a=1$ suffices. Taking $a=1$
with $m$ extra free bits in the encoding and dividing by $2^m$ gives
$d=\Theta(m)$ and $n=O_q(d^5)$.
\end{enumerate}

%% file: tours.tex
\heading{One cycle}\label{sec:tours}

Valiant~\cite[reduction~14]{Valiant} uses multiple routes and
interpolation for paths. The idea of amplifying cycles by a chain of
two-route links comes from Vijayaraghavan~\cite[rev.~1, \S4.1, p.~9]{Vij}.
We derive the lift count and packing deficit directly, without using
the parallel-path argument in rev.~2, Theorem~4.27.

\subhead{A source with a known multiplier}
In a row construction for Hamiltonicity a clause is visited through
one \emph{chosen} true occurrence. The clause $x\lor y\lor z$ has
seven satisfying assignments but twelve such choices over the
assignments. We first make the product of these multiplicities constant.

Write $E$ for the predicate that exactly one of three bits is true.
Compute the OR of two possibly signed inputs $x,y$ by fresh variables
$z,p,q',r$ and constraints
\begin{equation}\label{eq:gate}
 E(\bar x,p,r),\qquad E(\bar y,q',r),\qquad E(\bar z,x,q').
\end{equation}
Over the integers these read $x=p+r$, $y=q'+r$, $z=x+q'$.
If $x=0$ then $p=r=0$ and $q'=y$. If $x=1$ then $q'=0$,
$r=y$ and $p=1-y$. In each case $z=x\lor y$ uniquely. Use at most
two gates per clause, pinning its final literal true. With $g$ gates,
there are $v'=v+4g$ variables, $e=3g$ triples and $m$ pins.

Replace each triple by its disjunction and the three binary disjunctions
of the pairwise negations. Keep every clause, position and pin. We get
$m'=4e+m$ clauses and $w'=9e+m$ positions. For each valid triple the
four numbers of true positions are $1$ and a permutation of $1,1,2$.
Pins contribute one. Thus the product is $2^e$ on every satisfying
assignment, and auxiliary variables are determined.

Use Sipser's row construction~\cite[Theorem~7.46]{Sipser} with one
pair per occurrence as in \cite{Cslib}. For the exact count, give
each variable a bidirected path in the order
\[
  \text{left end},\ \text{guard},\
   (l_i,r_i,\text{guard})_{i\text{ an occurrence}},\
   \text{right end}.
\]
Put one connector between successive rows cyclically, receiving arcs
from both ends of the preceding row and sending arcs to both ends of
the next. For a clause make one vertex $c$. Add $l_i\to c\to r_i$
for a positive occurrence and $r_i\to c\to l_i$ for a negative one.

In a directed Hamiltonian cycle each guard uses both neighbours,
since using only one would close a separate two-cycle. This forces
the outside incidences of $l_i,r_i$. Either their mutual link is
used or both must use their own clause. Entering and leaving a clause
at different occurrences would strand a partner. The endpoints
must use their connectors, so each row runs in one direction, with
left-to-right meaning true. The cycles are therefore in bijection
with assignments and a choice of one true position in each clause.
This argument permits repetitions and opposite literals.

Split each vertex into an undirected in--middle--out path, replacing
arcs by edges from out to in. The middle forces both path edges and
traversing one path forward forces every path forward. Thus the
undirected Hamiltonian edge sets have the directed count, without
a factor for orientation or starting vertex. The graph $J$ is simple
and connected, by the connector ring and nonempty clauses.
There are $4v'+3w'+m'$ directed vertices and $8v'+8w'$ arcs before
splitting. Consequently
\begin{align}
 V=|V(J)|&=12v'+9w'+3m',&
 E_0=|E(J)|&=16v'+14w'+2m',\nonumber\\
 \beta(J)&=4v'+5w'-m'+1\le294m+1 .
 \label{eq:tour-size}
\end{align}

\subhead{A place value for length}
On every edge of a connected loopless graph $J$ put a chain of $L_0\ge3$
links using fresh interiors. Each link has a direct edge and a two-edge
path. It contributes a local triangle and increases the cycle rank
by one relative to an ordinary subdivided link. Every other cycle
takes one route on every link of each chain it visits. Indeed it cannot
turn inside a link without closing a local triangle, and cannot repeat
an old vertex. Thus it projects to an old cycle, allowing also old
digons if present. Conversely all choices of routes lift the cycle.

If the nonlocal members of a packing together visit $j>0$ chains,
they block $L_0 j$ triangles and number at most $2j$, by the capacity
of the first link of each chain. Thus all local triangles give the
unique maximum, and the deficit is $\beta(J)$. If $c_i$ counts old
cycles of length $i$, the new graph has
\begin{equation}\label{eq:cycle-lift}
                 f_1=L_0 E_0+\sum_i c_i 2^{L_0 i}.
\end{equation}
For the graph in \eqref{eq:tour-size} take $L_0=E_0+3$.
Counting edge subsets gives $c_i\le 2^{E_0}$. A general bound of $2^V$
would fail on $K_7$, with $6!/2=360$ Hamiltonian cycles.
Subtract the local term, read digit $V$
in base $2^{L_0}$ and divide by $2^e$. This recovers the source count
on the occurring variables. The graph has $O(m^2)$ edges and the
whole computation apart from the query is polynomial. Using two
paths of length two per link gives the same argument with local
squares and a simple bipartite graph.

%% file: shores.tex
\heading{One bond and two bonds}\label{sec:shores}

Goldberg, Gysel and Lapinskas~\cite[Proposition~12 and Lemmas~15--17]{GGL}
recover the number of independent sets from one count of bonds
(minimal edge separators). Their last step replaces each edge by
at least three two-edge paths. By Zhou's false-twin argument
\cite[proof of Lemma~9]{Zhou}, the internal stars form the unique
maximum packing. Any other bond separates a bundle's ends, blocking
all its stars. At most two disjoint bonds can separate that pair.
Here the root and spokes fix the deficit and let us test connectivity
on one or two terminal sets.

\subhead{Selecting the terminal pattern}
Use a root $z$ joined to each of $k$ terminals and no other edges
within this core. All vertices outside the core are independent.
Add $g$ ordinary vertices and designate $M$ unordered pairs of core
vertices as marks, by the following rules.
\begin{enumerate}
\item For one bond the terminals form a nonempty set $X$. Give
ordinary vertex $i$ neighbours $\{z\}\cup A_i$ with
$\varnothing\ne A_i\subseteq X$. Mark the spokes.
\item For two bonds the terminals are $X\od Y$, both nonempty. Give
ordinary vertex $i$ neighbours $A_i\cup B_i$, where
$\varnothing\ne A_i\subseteq X$, $\varnothing\ne B_i\subseteq Y$.
Mark the spokes and every pair in $X\times Y$.
\end{enumerate}
At each mark add $p$ vertices called markers, each with just the two
specified neighbours. With $L_0=g+pM$ outside vertices use
\begin{equation}\label{eq:marks}
 W=g+M+k+4,\qquad p=2k+2g+4\lceil\log W\rceil+10 .
\end{equation}
In particular $p>k$. Since $p\le8W$ and $L_0+1\le9W^2$,
\begin{equation}\label{eq:leak}
              2^p>3^k(L_0+1)^2\,4^g .
\end{equation}

The $L_0$ outside stars are disjoint bonds, since removing one outside
vertex leaves a connected graph. These are exactly the bonds with the entire
core on one shore, by connectivity of the other shore. Every other bond crosses
a spoke, preventing the use of all $p$ marker stars there. At most $k$
such bonds fit. Thus the outside stars win uniquely and $d=k$.
The graph is simple and connected. Uniqueness uses only $p>k$.
The stronger bound \eqref{eq:leak} is for the decoding.

\begin{lemma}\label{lem:filter}
For one bond, $\lfloor f_1/2^{pM}\rfloor$ counts subsets of ordinary
positions for which the selected hyperedges $A_i$ connect $X$.
For two bonds, $\lfloor f_2/2^{pM}\rfloor$ counts subsets connecting
both $X$ by the $A_i$ and $Y$ by the $B_i$, using the same positions.
Connectivity includes all terminals, even isolated ones.
\end{lemma}
\begin{proof}
Give each vertex a bit per bond indicating the shore away from $z$.
For an ordered pair of bonds, codes on an edge may differ in at most
one bit. Thus the root is $00$ and each terminal has code $00,10$
or $01$. For one bond just use one bit. For a bond varying on the
core, each outside vertex must have a same-bit neighbour, by connectivity
of each shore to its core vertices. For a bond constant there, first
specify its star. This fixes the entire bit, including the exceptional
vertex.

For each bit specify such a star or indicate variation on the core.
Given these specifications and the terminal codes, a marker on equal
codes has at most one choice, and one on different codes has at most
two. Indeed an equal bit is forced for a varying bond. When two bits
differ, the edge rule leaves only the two intermediate codes, and
fixed star bits can only restrict the choices. Thus patterns having
an equal-code mark contribute at most
\[
              3^k(L_0+1)^2 4^g\,2^{p(M-1)}<2^{pM}
\]
even before removing order, by \eqref{eq:leak}.

To separate all marks for one bond, every terminal must be away
from the root. Each ordinary vertex can stay with $z$ or join its
$A_i$ on the far shore. Markers have two choices and cannot join
different terminals. The root shore is connected, and the other
shore requires exactly the stated connectivity.

For two bonds, separating every spoke excludes $00$ on terminals.
Separating $X\times Y$ makes one side all $10$ and the other all
$01$. Fix that order. Each ordinary vertex must use $00$ or $11$,
since it sees both sides. The $11$ vertices simultaneously join
their $A_i$ and their $B_i$ on the respective far shores. The $00$
vertices attach to a terminal on each root shore, already connected
by spokes. Each marker has two choices. On a spoke it takes either
endpoint code, and on a cross pair it takes $00$ or $11$. Every
choice attaches on both shores where needed and on each far shore
touches at most one terminal. Thus all $2^{pM}$ choices are free
once the two connectivity tests pass. Interchanging $10,01$ cancels
the division by two for unordered pairs. The small remaining
contribution disappears under the floor in both cases.
\end{proof}

\subhead{A signed digit for assignments}
Write $C$ for the quotient in Lemma~\ref{lem:filter}.
Expanding over subsets of positions and using \eqref{eq:partition}
gives, for the pair,
\begin{equation}\label{eq:joint}
 C=\sum_{P\text{ on }X,\ Q\text{ on }Y}\mu(P)\mu(Q)
              \prod_i\big(1+E_P(A_i)E_Q(B_i)\big).
\end{equation}
Indeed both partitions must coarsen the component partitions of the
selected hyperedges. For one bond omit $Q$ and its tests. The alternatives in \eqref{eq:onebond} have become a joint choice
in \eqref{eq:joint}. A position is selected on both sides or neither.

On each terminal set place a terminal for each variable to be assigned
there, and one anchor for each value in a common palette. Write $u$
for the total number of variables. A membership test is the pair of
a variable and one allowed value. Forbid each pair of distinct anchors
on the same side from lying together. We may also forbid other nonempty
sets from lying together, or forbid simultaneous tests on opposite
sides. A one-sided test in \eqref{eq:joint} uses any singleton as
the other set.

Use $t_0=4(k+1)^2$ copies of each membership and $(u+1)t_0$ of
each forbidden test, as separate ordinary vertices. In base $Z=2^{t_0}$
the exponent for a partition or pair is the number of true memberships
plus $u+1$ times the number of triggered prohibitions, before copying.
At exponent $u$ no prohibition is triggered. Anchors are separate, so
at most one membership per variable holds and hence exactly one must
hold for each. No further blocks are possible. Conversely every allowed
assignment determines its partitions uniquely. For palette sizes
$b_X,b_Y$ the multiplier at this exponent is
\begin{equation}\label{eq:palettes}
        (-1)^{b_X+b_Y-2}(b_X-1)!(b_Y-1)! ,
\end{equation}
or $(-1)^{b_X-1}(b_X-1)!$ with one palette.
The total absolute weight is bounded by $k^{2k}<Z/2$, using at most
$k^k$ partition choices and $k^k$ for the factorials. Apply
Lemma~\ref{lem:digit} to $C$ before dividing by this signed multiplier.

\step{One bond}
Take two anchors $\mathrm T,\mathrm F$ and a terminal for each
literal $x,\bar x$ of each variable. Give each literal both memberships.
Forbid complementary literals together. For each clause forbid the
set of its literals together with $\mathrm F$. This works even for
arbitrary nonempty clause widths, repetitions and tautologies, charging
all incidences. It gives $d=2v+2$ and the digit at $2v$ is the
\emph{negative} of the assignment count. The graph has polynomial size,
in particular $O(m^5)$ edges for the width-three source.

\step{Why a colouring reduction needs care}
The one-palette construction also counts colourings with three anchors,
all three memberships per vertex of a graph and a prohibition per edge.
Its digit is $2!$ times the number of labelled proper three-colourings.
A direct split of a clause into
$\operatorname{NAE}(x,y,w)$ and $\operatorname{NAE}(\bar w,z,\mathrm F)$,
where NAE means not all equal, gives nine extensions over seven
satisfying assignments on distinct inputs. Both $w$ work when $x\ne y$
and $z$ is true.

An exact route starts instead with \eqref{eq:gate}. For each exact-one
triple require NAE on the triple and on each pair with constant
$\mathrm T$. Use a reference triangle for true, false and base, a
complementary pair per Boolean variable joined to each other and to
base, and join pinned literals to false. For each NAE test add a triangle
whose vertices are each adjacent to the corresponding input. Equal
inputs make it impossible. Otherwise the triangle vertex adjacent to the odd input
must take the repeated input colour, and the other two can interchange.
Thus there are $6\cdot2^{4e}$ colourings per assignment, apart from
the later digit factor $2!$. The graph has at most $3+2v'+12e\le
94m+3$ vertices, giving $d\le94m+6$. This also explains the
$6\cdot 2^2\cdot9=216$ colourings from the uncorrected single clause.

\step{Two bonds}
Use the two palettes for a bipartite system of lists and forbidden
cross assignments. For a forbidden pair of values, test the variable
with its value on each side simultaneously. Partition both the $v$
variables and the $m$ clauses into consecutive batches of size
\[
               a=\max\{1,\lfloor\log(m+2)/6\rfloor\}
\]
except possibly the last of each kind. Each variable batch gives one
left variable with the list of its assignments. Each clause batch gives
one right variable with the list of assignments to \emph{exactly} its
distinct variables satisfying all those clauses. Index each list
injectively in a palette on its side, of size at most $2^a$ and
$2^{3a}$ respectively. Empty lists give zero immediately. Forbid
disagreement on overlaps. Every satisfying assignment fixes all right
values and every valid tuple gives one satisfying assignment. Choosing
witness literals on the right could overcount.

Use maximum list sizes for the palettes. We have
$d=k=\Theta(m/\log(m+2))$ since all clause batches are kept and
$v\le3m$. There are $O(m^{8/3})$ tests of bounded size before
replication, by at most $O(m^2)$ batch pairs and $2^{4a}$ value pairs
per pair. There are $O(m^3)$ copies per test and $M=O(m^2)$ marks.
Thus \eqref{eq:marks} gives $O(m^{23/3})$ edges and $O(m^8)$
edge-list bits. All powers of two used in decoding have polynomial bit
length, and so do the signed factorials. In both constructions the
query and all arithmetic cost polynomial time apart from the oracle.

\subhead{Completeness and positivity}
This proves the hardness claims of Theorem~\ref{thm:hardness}.
For membership use incidence vectors of the circuits in strictly
increasing order. Test disjointness and minimal dependence by ranks,
or use the graph tests above. This gives exactly one certificate per
packing and completes the proof.

Positivity of a raw answer is much easier. For $f_1$ test dependence,
existence of a cycle or existence of a nonloop edge for bonds. For
two bonds discard loops and isolates. Two nonadjacent remaining
vertices suffice, since their disjoint nonempty stars contain bonds.
In a clique two nonconstant cut bits force complementary vertex codes
(a subset of the square without opposite corners is constant in one
bit), giving an edge cut twice. Thus the reductions use the
\emph{decoded} number even for decision.

%% file: powers.tex
\heading{Exponent powers under the Satisfiability Hypothesis}\label{sec:powers}

Following Stearns and Hunt's power index approach~\cite{SH}, consider
CNF of width at most three with $m$ clauses and full bit length $L$.
\begin{itemize}
\item The clause form of $\SH$ asserts that no fixed $0<\alpha<1$
permits deterministic decision in time $2^{O(m^{1-\alpha})} L^{O(1)}$
on all inputs.
\item $\cSH$ makes the same exclusion for counting satisfying
assignments exactly.
\end{itemize}
Thus $\SH$ implies $\cSH$ by positivity. We use only $\cSH$.
For comparison with \cite[Lemma~2.1]{MITH}, removing free bits and
renumbering as in Section~\ref{sec:encoding} gives $m\le v+m\le4m$
and $O(m\log(m+2))$ bits. Decreasing the fixed power saving absorbs
logarithmic losses.

For any specified class of inputs define its \emph{exponent power}
for a task to be the infimum of $p\ge0$ admitting a deterministic
$O^*(2^{O((d+1)^p)})$ algorithm. A cap on $n$ is a promise, with
constants fixed independently of the instance.

\begin{theorem}[Powers under $\cSH$, also under $\SH$]\label{thm:powers}
For $f_1$ and $F$ over any fixed $\F_q$ the powers are
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{l@{\qquad}c}
\text{length restriction} & \text{power}\\ \hline
\text{none} &2\\
 n\le 2^{C d^\theta}\quad(C,\theta>0)&1+\min\{\theta,1\}\\
 n\le C d^K\quad(C>0,\ K>1)&1\\
 n\le C d\quad(C>1)&1 .
\end{array}
\]
For cycles $f_1$ and $F$ have power one, even under
$|E|\le C d$ for fixed $C>1$. For bonds $f_1,f_2$ and $F$ have
power one. The graph claims hold even for simple connected graphs.
These conclusions persist with the unique
maximum and true deficit supplied. In the field rows one may also
supply the deletion certificate of Section~\ref{sec:encoding},
with the linear row then asserted for $C\ge19$.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:algorithms} gives all the upper powers, using
$\log(d+2)=O((d+1)^\epsilon)$ for every fixed $\epsilon>0$.
For the opposite direction we track time outside the solver as well.
A fixed power saving must hold also in the logarithm of the construction
and decoding costs, the number of calls and the polynomial factors
in the explicit query lengths, apart from polynomials in $L$.

\step{Field, large lengths}
Without a cap, the square-root block choice in \eqref{eq:length}
takes $2^{O_q(\sqrt v)}$ time after parsing, even allowing polynomial
query overhead. A solver of power $p'<2$ would yield a source exponent
$O_q(\sqrt v+(v+1)^{p'/2})$, a fixed power saving in $m$.

With the exponential cap suppose $p'<1+\min\{\theta,1\}$. Fix a
rational number
\[
          \max\{0,p'-1\}<\eta<\min\{\theta,1\}.
\]
Use $a=\lceil v^{\eta/(1+\eta)}\rceil$, computable by integer powers
and comparisons. Then $d=\Theta(v^{1/(1+\eta)})$ and
$\log n=O_q(d^\eta)=o(d^\theta)$. Thus any fixed positive $C$ works
beyond a fixed cutoff. The two contributions to the exponent have
powers $\eta/(1+\eta)$ and $p'/(1+\eta)$ in $v$, both below one.
This argument works for real cap parameters. It concerns all instances
below the cap as a class and says nothing about an arbitrary thin
band within it.

\step{Graphs and short field instances}
The graph reductions have polynomial overhead and $d=O(m)$.
For the polynomial field row, Appendix~\ref{app:short} gives
polynomially many queries with $d=O(m\log(m+2))$ and $n\le19d$,
including the certificate. These fit $C d^K$ for large $d$.
Any queries of bounded $d$ here have bounded length and can be solved
directly. The same appendix supplies the plain linear bound for both
field and cycle instances for every $C>1$. In all cases a solver of power $p'<1$ yields source exponent
$O((m\log(m+2)+1)^{p'})$ apart from polynomial overhead. This gives
a fixed saving. The scalar lower bounds pass to $F$ by projection.
\end{proof}

At $\theta=0$ the indicated exponential cap would be constant.
A sublinear polynomial cap permits only bounded $n$, since $d\le n$.
For $n\le C d$ with $C\le1$ there are no nonempty instances, since
positive corank entails a circuit.

An infimum of one leaves open whether a linear exponent suffices.
Indeed $(d\log(d+2))^{1-\epsilon}=O((d+1)^{1-\epsilon/2})$
for $0<\epsilon<1$. A bound $2^{O(m/\log(m+2))}$ on the decoded source
time, up to input polynomials, would yield no contradiction here.
The next comparison requires a separate premise.

%% file: rows.tex
\heading{Exponent orders under a row-clique hypothesis}\label{sec:rows}

In $k\times k$ Clique an explicit graph on $[k]\times[k]$ is given.
Is there a clique with exactly one vertex from each row? Columns may
repeat, so at $k=2$ the edge $(1,1)(2,1)$ suffices. Relations between
rows are arbitrary. Lokshtanov, Marx
and Saurabh~\cite[\S2.1, Theorem~2.4]{LMS} formulated this problem and
derived a lower bound from ETH. We take the bound itself as a separate
decision conjecture, Szeider's $k\times k$ Clique Hypothesis
\cite[v4, \S2]{Szeider}.
\begin{quote}
$\rowH$ excludes a uniform deterministic algorithm for this decision
problem in time $2^{o(x)}k^{O(1)}$ with $x=k\log(k+2)$.
\end{quote}
Nine balanced groups of rows give at most $k^{\lceil k/9\rceil}$ compatible
tuples per group. Even with the constant saving for nine-clique
\cite[Theorem~1.2]{VWZ}, the resulting bound has exponent of order $x$.
The conditional bound in \cite[Proposition~3]{Szeider} gives
$2^{o(x)}$ for $o(k\sqrt{\log k})$ constrained row pairs.
The bound in \cite[Theorem~1.2]{Nguyen} fixes the maximum constraint
degree. Here every pair of rows may be constrained.

\begin{theorem}[Orders under $\rowH$]\label{thm:rows}
Under $\rowH$ each of the following tasks excludes time
$O^*(2^{o(S)})$ at the indicated scale. The field is fixed.
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{l@{\qquad}l}
\text{task} & S \\ \hline
 f_1\text{ over }\F_q,\ \text{unrestricted length} & d^2\\
 f_1\text{ over }\F_q,\ n\le C_q d^8\text{ for a sufficient constant }C_q
       & d\log(d+2)\\
 f_1\text{ for bonds} & d\\
 f_2\text{ for bonds} & d\log(d+2)
\end{array}
\]
All four exclusions allow the annotations of Theorem~\ref{thm:hardness}
and pass to $F$.
\end{theorem}
\begin{proof}
Each map below counts the row choices exactly in one query. The
scale is $O(x)$ and all other costs, including fixed powers of the
query lengths, are $2^{o(x)}$. An alleged solver would decide the
row problem by positivity after decoding. This composition also
works if some deficits stay bounded, by using a constant bound on
the parameter factor below any fixed threshold. Take $k\ge2$.

\step{Two field lengths}
Group consecutive rows in blocks of $r_0$ with a possibly short
last block. Put
\[
 l=\lceil k/r_0\rceil,\qquad b=\lceil\log_q k\rceil,\qquad a=r_0b .
\]
Use $b$ field symbols to encode each of the $k$ columns injectively.
List only internally compatible block words, with fixed padding.
Use the construction of Section~\ref{sec:encoding} with \emph{two}
copies, one unit per block per copy and a separate vertical summand
of dimension $a$ for each copy. Forbid all nonzero vertical vectors,
unequal words in aligned copies and incompatible words from first
copy $i$ and second copy $j$ for $i<j$, using the corresponding sums.
Compatibility requires every cross edge. Empty lists can be detected
during enumeration. As before, the signed digit at $2l$ counts the
row cliques times $q^{\binom{2a}2}$, since the codimension is even.
The lengths satisfy
\[
            d=2l+2a+1,\qquad
            n=O_q\big(d^4(l+1)^2 q^{2a}\big).
\]
Indeed there are $O((l+1)^2 q^{2a})$ positions before replication,
since each block has at most $q^a$ words. The replication and markers
cost a factor $O_q(d^4)$ as in \eqref{eq:length}.

Taking $r_0=\max\{1,\lfloor\sqrt{k/b}\rfloor\}$ gives
$d^2=O_q(x)$ and total construction and decoding cost
$2^{O_q(\sqrt x)}$. Taking $r_0=1$ gives $d=\Theta_q(k)$,
$d\log(d+2)=O_q(x)$ and $n=O_q(d^8)$, in polynomial time.

\step{One bond}
Use $v=k\lceil\log k\rceil$ bits as row addresses
\cite[Proposition 2(c)]{Szeider}. Forbid each unused code and each
missing cross-row edge by a clause false just on that local pattern.
There are $O(k^4)$ clauses of width at most $2\lceil\log k\rceil$.
Retain even unconstrained address bits. The direct literal construction
in Section~\ref{sec:shores} is polynomial and gives $d=2v+2=O(x)$.

\step{Two bonds}
Give each row one variable on each side with all $k$ values.
Forbid unequal aligned choices and missing edges from left $i$ to
right $j$ for $i<j$. This is bijective with row cliques. At membership
degree $2k$ the factor \eqref{eq:palettes} is $((k-1)!)^2$.
The $O(k^4)$ bounded-size tests have $O(k^3)$ copies each, and
$O(k^2)$ marks give $O(k^9)$ edges in total by \eqref{eq:marks}.
There are $4k$ terminals, so $d=4k$ and $d\log(d+2)=O(x)$.
\end{proof}

\step{Scope of the field comparison}
The polynomial row gives a sufficient cap. Its order need not hold
at smaller lengths. For instance on $n=O(d)$ even subset enumeration
counts individual circuits in $2^{O(d)}$ time. For
$n\le 2^{C d^\theta}$ with fixed rational $0<\theta\le1$ and $C>0$,
the same field map gives scale $d^{1+\theta}$. Indeed let $z=kb$
and take $r_0\sim\kappa z^{\theta/(1+\theta)}/b$ by rounding, with
a small fixed positive rational $\kappa$. Then $d\ge 2z/a$,
$d^{1+\theta}=O_q(x)$ and
\[
          \limsup\frac{\log n}{d^\theta}
             \le 2^{1-\theta}\kappa^{1+\theta}\log q<C .
\]
The overhead has exponent $O_q(a+\log k)=o(x)$. For $\theta>1$
the unrestricted construction fits eventually. Rational slack as
in Theorem~\ref{thm:powers} would lose the precise order, so for a
solver promised correct only within its cap we make no general
intermediate-order assertion for arbitrary real $\theta$.

Theorems~\ref{thm:algorithms} and~\ref{thm:rows} thus place the
change of order for bonds at the second coefficient under $\rowH$.
These comparisons concern deterministic time up to constants in the
exponent. No such lower comparison for cycles follows here. The
missing-edge clauses above can use $\Theta(k^4\log k)$ literal
positions, and the tour construction pays for them all.

%% file: short.tex
\heading{Short queries by interpolation}\label{app:short}

We prove the short-length assertion used in
Theorem~\ref{thm:powers}. These are polynomial-time \emph{Turing}
reductions. Compare Valiant's path interpolation~\cite[reduction~14]{Valiant}
and the stretches and thickenings used for Tutte interpolation
in \cite[\S7]{JVW}. Here the two-terminal graphs must also keep
the query length linear in its deficit.

\begin{proposition}\label{prop:short}
From a width-three formula with $m$ clauses one can recover its count
in polynomial time using polynomially many $f_1$ queries with
$d=O(m\log(m+2))$, on either of the following classes.
\begin{enumerate}
\item Simple connected graphs for cycles, with at most $27d$ edges.
\item Matrices over any fixed $\F_q$ with at most $19d$ columns,
simple dual and the deletion certificate of Section~\ref{sec:encoding}.
\end{enumerate}
All queries supply the unique maximum and $d$. In either case,
retaining these last two annotations, the length can instead be at
most $C d$ for any fixed $C>1$, without the extra matrix promises.
\end{proposition}

\begin{proof}
Use the connected graph of \eqref{eq:tour-size} with $V$ vertices,
$E_0$ edges and cycle counts $c_i$. To recover $c_V$ use $V+1$
different bit strings of length $\lceil\log(V+1)\rceil$.
For each string build a two-terminal graph starting with a digon.
For each bit append a digon in series and, for bit one, add a direct
edge from the initial to the new final terminal.

Give each edge weight eight, multiplied along paths and cycles.
Let $P$ be the sum of weights of simple terminal paths and $A$ that
of cycles within the graph. The initial pair is $(16,64)$ and a bit
$b$ effects
\[
                (P,A)\longmapsto(16P+8b,\ A+64+128bP).
\]
Indeed an added direct edge closes any extended terminal path.
The $P$'s are distinct by base sixteen. Every edge lies on a cycle.
The initial step and each subsequent step contribute at most three
edges and at least one unit of cycle rank.

Replace each old edge with its own copy of this same graph to form
$J$. Write $E_J=|E(J)|$ and $d_0=\beta(J)$. The cycle ranks of the
copies add to the old cycle rank, by counting new vertices and edges,
so $E_J\le3d_0$ and $d_0=O(m\log(m+2))$. A cycle visiting more than
one copy uses a single terminal path in each visited copy, since
there are only two boundary vertices. It projects to an old cycle.
Thus
\begin{equation}\label{eq:interpolate}
             \sum_{C\text{ cycle of }J}8^{|C|}
                  = E_0 A+\sum_i c_i P^i .
\end{equation}
Subtract the known internal contribution and interpolate the polynomial
of degree at most $V$, then use the multiplier from
Section~\ref{sec:tours}. The recurrence gives polynomial-bit nodes
and weights, and the left side is at most $2^{4E_J}$. Even a common
denominator made from all pairwise differences of the nodes has
polynomial bit length, so exact interpolation costs polynomial time.

For cycles evaluate the left side by \eqref{eq:cycle-lift} with
three links per edge of $J$, subtracting $3E_J$. The graph is simple
even when $J$ has digons, with $9E_J\le27d_0$ edges. The deficit is
$d_0$ and the local triangles win uniquely.

\step{Field evaluation}
Orient the edges of $J$ arbitrarily and take the matrix whose rows
are signed fundamental circulations, normalized at the chords of a
spanning tree. Its chord columns form an identity of order $d_0$.
It spans the flows satisfying conservation, since subtracting the
chord flows leaves a flow on a tree, necessarily zero by leaf removal.
A minimal nonzero flow support is precisely a cycle. Each support
has minimum degree at least two on its incident vertices, so contains
a cycle supporting a flow. On that cycle conservation fixes the flow
up to scalar. In particular no column $v_e$ of this matrix is zero.

Use actual unit labels as a core of dimension $d_0$ and, for each
edge $e$, add three private pairs with offsets $0,v_e$. This dual is
simple. As in \eqref{eq:high} the chord pairs ensure a unique pure
maximum and the same three-pair deletion certificate. The deficit is
$d_0$. For a nonzero core form, the zero directions in \eqref{eq:pivot}
are spanned by the killed $v_e$, since the killed units are already
among them. Thus a form qualifies exactly when its flow support is a
cycle. Each hit edge gives $2^3$ independent choices. The result is
$3E_J$ plus the left side of \eqref{eq:interpolate}, on
$d_0+6E_J\le19d_0$ labels.

\step{Padding for plain linear caps}
It suffices to pad the cycle queries, using a signed incidence
representation for their cycle matroids over any field.
Fix $1<C_0<C$ rational and an integer $l\ge3$ with
$C_0(1-2/l)>1$. On a sufficiently large fixed number $s$ of vertices
add $s$ cycles of length $l$, each on vertices of current degree
less than $4l$ and pairwise distance greater than $l$. This is
possible greedily. Degrees stay even and at most $4l$.
Before each step average degree is below $2l$, leaving more than
half eligible, and a radius-$l$ ball has bounded size depending only
on $l$. A cycle using both old and new edges contains an old path
between distinct chosen vertices, so is longer than $l$. Thus only
the designated cycles attain the girth. They partition all edges,
giving the unique maximum. The deficit $d_*$ satisfies
\[
                    d_*\ge s(l-2),\qquad sl<C_0d_* .
\]
Drop isolates and identify one vertex of each nontrivial component
with a common vertex of the query. Cycles stay within summands, so
optima, deficits and scalar counts add. A linear number of copies
suffices by the strict slack $Cd_*-sl>0$, with their fixed counts
subtracted on decoding. One can choose the copy count using a fixed
rational bound between $C_0$ and $C$. This preserves simplicity of
the graph and the bound $d=O(m\log(m+2))$.
\end{proof}

%% file: external.tex
\heading{A separate implication for fixed cycle counts}\label{app:external}

Only the speedup in this appendix depends on the external algorithm.
Compare Tulsyan's sign factorization and single-cycle identities
\cite[Proposition~5.5 and \S11]{Tulsyan} and exploratory note~\cite{Notes}.
Here we count several edge-disjoint cycles, possibly sharing vertices,
instead of specifying the length of one cycle.

\step{External input}
Assume the following Boolean case of the Ring CSP bound in
Gaspers~\cite[v1, \S2.1, Remark~3, Theorem~27 and Table~2]{Gaspers}.
For space see the paragraph on Theorem~27 in the proof of Proposition~69(a).
Each constraint has an explicitly listed set of Boolean variables
(its scope) and an oracle returning a value in $\Z/2^P\Z$ for each
local assignment.
Compute the sum over assignments of the product of constraint values.
If $L$ is total scope size, counting incidences, and $B$ the maximum
scope size, assume a uniform deterministic bound of
\[
                 2^{O(L/\sqrt{\log(2+L/B)})}
\]
operations, uniformly in $P$, with $L^{O(1)}$ working bits and ring
elements. This is for reduced instances. Factor out empty scopes as
scalars and unused variables as powers of two, handling the empty
product directly.
Count control arithmetic at bit cost and each ring operation or oracle
call as one step. Charge separately for the bit time and space of
these calls, input and output. An element
uses $P$ bits, polynomial in the original input size but possibly
much larger than $L$. We verify the reduction below and take the
external algorithm as a hypothesis.

\begin{proposition}[Conditional on the external input]\label{prop:external}
For each fixed $j\ge1$, the number $f_j$ of packings of $j$ cycles
is computable in deterministic polynomial space and time
$O_j^*(2^{O_j(d/\sqrt{\log(d+2)})})$.
\end{proposition}

\begin{proof}
Use the polynomial-time forest construction of
Section~\ref{sec:cycles}, with $H,\ell,D_v,m_v$ as there. Write
$M=|V(H)|+|E(H)|=O(d)$ and $N=|E(G)|$. By the retained rank test and
the fact that every retained group here is still fundamental, we need
packings of cycles of $H$ excluding the pure designated digons, weighted
by \eqref{eq:digons}. We describe a signed count on $H$.

\step{Cancellation}
For $0\le a\le j$ give the cycles $a$ named colours.
An edge is absent or has a colour, an orientation and a mark bit.
For each colour, every vertex must have no incident edge of that
colour or have one entering and one leaving, with equal marks. Fix
one active root per colour, unmarked, and require every earlier vertex
in a fixed order to be inactive for that colour. Sum over root tuples,
allowing coincidences. Forbid both edges of any $D_v$ in a single
colour. This local test excludes exactly such a digon component, since
both its ends would be saturated in that colour.

Each colour now gives a nonempty union of vertex-disjoint directed
cycles. Its marked cycles define a permutation $\sigma$ of all
vertices by following their arrows and fixing \emph{every} other
vertex. Give the colour sign
\[
                   (-1)^{\#\text{ marked edges}}\sgn(\sigma).
\]
Each marked cycle of length $b$ contributes $(-1)^b(-1)^{b-1}=-1$.
Marks are constant around cycles. The root cycle cannot be marked,
and the choices on any additional cycle cancel. This is independent
for the different colours.

At one specified endpoint per $D_v$ include a factor $(1+z)^{m_v}$
if neither edge is used, and $2^{m_v-1}$ otherwise. This factor is
independent of marks and paid only once, including when two colours
use the two edges. Write $Z_a(z)$ for the resulting signed sum.
For $a=0$ use just the missed factors. Then
\begin{equation}\label{eq:external}
       f_j=[z^j]\,(1+z)^\ell
                 \sum_{a=0}^j z^a\,\frac{Z_a(z)}{2^a a!}.
\end{equation}
After cancellation every colour gives exactly one cycle. There are
two orientations even for a labelled digon, and $a!$ colourings of
a packing. Thus the divisions are exact over the integers, coefficient
by coefficient.

\step{Local signs}
Split vertices into $g$ blocks. For one colour order the sources
and targets of $\sigma$ identically by blocks, which conjugates the
permutation. Give each arrow a distinct token known at both ends,
the marked edge label or a separate fixed-point label. Within each
block sort outgoing arrows by (target block, token) and incoming arrows
by (source block, token). Both sorting signs are local. In the sorted
orders the map just transposes a row-major list of cells into column
order, preserving the token order inside each cell. If $p_{rs}$ is
the parity of the number of arrows from block $r$ to block $s$, the
remaining sign is
\begin{equation}\label{eq:parity}
              (-1)^{\sum_{r<r',\ s>s'}p_{rs}p_{r's'}} .
\end{equation}
Indeed each inverted cell pair crosses every arrow of one with every
arrow of the other. Multiplying by both local sorting signs gives
$\sgn(\sigma)$. The diagonal parities include the fixed points.
Use this calculation for each colour. The sign from the number of
marked edges can be charged at their tails.

\step{Scopes}
For large $M$ take $g=\lceil M^{1/4}\rceil$. At most $2g$ vertices
have degree greater than $M/g$. At each such vertex branch on the
entire incident state, with at most $2a$ occupied edges. Pin all
other incidences there absent. Reject inconsistencies and use each
pin also at the other endpoint. These disjoint branches cost
$2^{O_j(g\log M)}$ up to polynomial factors. Keep the original pair
information for all local tests and weights, even when both codes
are now fixed absent. Greedily put vertices into the least loaded of
$g$ blocks with load one plus the degree after dropping pinned absences.
Total load is $O(M)$ and one item costs $O_j(M/g)$, so every block has
load $O_j(M/g)$. Keep the original order for testing the least roots.

Give each unpinned edge one shared code of
$\lceil\log(1+4a)\rceil$ bits. A block constraint reads all incident
codes, rejects invalid states, checks the vertex and pair conditions,
and supplies its weights and local signs. For each colour it also
checks $g$ Boolean variables against its outgoing parities.
One further constraint on the $a g^2$ parity bits supplies all the
signs \eqref{eq:parity}. Thus each valid edge state has precisely one
extension. Sharing codes lets a crossing edge occur in two block
constraints and an internal edge in just one. The total width is
$L=O_j(M)$ and the maximum width is
$B=O_j(M/g+g^2)=O_j(M^{3/4})$.
No table of constraint values is needed. All evaluations use polynomial
bit time and space for the precisions below.

If $L\le M^{7/8}$ enumerate assignments to the remaining variables.
Otherwise $\log(2+L/B)=\Omega_j(\log M)$, as required for the external
bound. The root tuples, branches and these two cases fit time
$O_j^*(2^{O_j(M/\sqrt{\log(M+2)})})$. Bounded $M$ can be handled by
enumeration.

\step{Precision}
Each $Z_a$ has degree at most $N$. Evaluate at $z=0,\ldots,N$.
There are at most $(1+4a)^{|E(H)|}$ states. Each valid state fixes
its least roots, its branch of pins and all parities. Since
$\sum_v m_v\le N$, absolute weight per state is at most $(N+2)^N$.
Take $P$ equal to two plus the bit length of the product of these
bounds. This is $O_j(M+N\log(N+2)+1)$ bits.
For each $a,z$, \emph{sum over all roots and branches modulo $2^P$}
before lifting. The aggregate has absolute value below $2^{P-1}$,
so take its centred integer representative and only then divide by
$2^a a!$. A branch need not be divisible, and for $a>0$ the divisor
is not a unit in the ring. Interpolate each quotient over the rationals
as in Appendix~\ref{app:short}, then apply \eqref{eq:external}.
Ring operations and evaluations cost polynomial bit time. Processing
branches and evaluations successively gives polynomial space.
\end{proof}

\keepheading
Without the external bound, direct enumeration of the edge states
in \eqref{eq:external} takes $O_j^*(2^{O_j(d)})$ time and polynomial
space. The faster rate depends on fixed $j$ and does not extend by
this argument to the whole distribution.

%% file: main.bbl
\begin{thebibliography}{99}
\bibitem{Gaspers}
S.~Gaspers, A refutation of \#ETH via Ring CSPs, and its algorithmic
consequences, \ax{2612.34699v1}.
\end{thebibliography}
